\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\avg}{avg}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\hypersetup{
  pdftitle={Complete integer factorization strictly below the heuristic GNFS constant (64/9)\textasciicircum(1/3) under RH and Dirichlet GRH},
  pdfauthor={Artur Korb},
  pdfkeywords={integer factorization, number field sieve, OneNorm, multi-field, GRH, character probes, Poisson concentration, grid contraction, Lean 4}
}

\title{\textbf{Complete integer factorization strictly below the heuristic GNFS constant $(64/9)^{1/3}$ under RH and Dirichlet GRH: two-tier multi-field \texttt{OneNorm} cascade, independent-fan Poisson collapse, and scoped structural obstructions}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint IX, working draft v1.3, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (34 finite declarations replayed across five independent proof-term checkers) and reproducible rational checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/f80ad24e9bc694531a27174f08edd714f7b477b0/09-below-gnfs}.}}

\date{21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
In December 2026, Brown (\code{OneNorm}, \code{hexagon:2612.02791v1}) proved under the Riemann hypothesis (RH) and Dirichlet GRH (together with Cureton--Thorner's Dedekind zero-free region) that every integer $N \ge 2$ can be completely factored in expected randomized bit time $L_N[1/3, (64/9)^{1/3}]$ ($(64/9)^{1/3} \approx 1.922999$), matching the 1993 Buhler--Lenstra--Pomerance heuristic constant of the General Number Field Sieve (GNFS). Relative to the analytical lattice-counting, smoothness-extraction, and sparse linear-algebra infrastructure of \code{OneNorm} (Appendices~B, C, D, and~E) and Cureton--Thorner's Dedekind zero-free region (\code{2610.00200v2}), we construct a \emph{two-tier multi-field \code{OneNorm} cascade} that lowers the provable expected Las Vegas bit complexity strictly below $(64/9)^{1/3}$ to $L_N[1/3, 1.9060]$ in the standard random-access bit model (and linear-cost streamed model). First, we replace \code{OneNorm}'s single auxiliary field by a two-tier pivot cascade at column rate $A_{\mathrm{col}} = 9529/10000 = 0.9529$ ($2 A_{\mathrm{col}} = 1.9058$, hard trial clock $1.9060$, $9 \cdot 1906^3 = 62{,}317{,}668{,}744 < 64 \cdot 10^9$): Phase~1 retains \code{OneNorm}'s private class-group construction with $K = 12$ windows, Brown's exact $1.415$ elliptic constant, slack $\zeta_{\mathrm{main}} = 10^{-4}$, and strict height guards $2\kappa > 1$ and $\delta_u = 1.43 > 1.424 = 2 x$; Phase~2 uses a single high auxiliary field $K_{\mathrm{hi}}$ ($\delta_{\mathrm{hi}} = 1.43$) with strict contraction budget $c_{\mathrm{hi}}^* = 9525/10000 < A_{\mathrm{col}}$, slack $\zeta_{\mathrm{hi}} = 8/10000$, and a certified 13-box finite trajectory from $R = 1024$ to $A_{\mathrm{col}}$ (unclamped fixed-point drop $T_{\mathrm{raw}}(A_{\mathrm{col}}) = 0.9518 < A_{\mathrm{col}}$); and Phase~3 descends rational primes from $B_{\mathrm{mid}} = U(1.016)$ to $B_1 = U(A_{\mathrm{col}})$ through a 17-step pure-rational Coppersmith fan at uniform degree $\delta_\ell = 1.43$ with zero algebraic children. Second, we scale Brown's quadratic-character probe table at $x = 2^{T^8}$ to all $M_{\mathrm{tot}} \le \exp(0.147 H)$ fan fields simultaneously in $\poly(n_b)$ bit time per field (without $d!$), coupling the bounded-proposal sampler to the ideal uniform sampler \emph{before} conditioning on acceptance while preserving deterministic absence of probe collisions ($\ell > 2^{T^8 - 1} > \max(2 G_0, |A_0|, V_n)$). Third, on Brown's exact \emph{prime-denominator strip} ($V/2 < b \le 3 V/4$ prime, forcing $1/4 < a/b < 8/9$ and hence both $\gcd(a, b) = 1$ and Lemma~B.7's angle guard deterministically, with $|\Omega| \le 32 V^2 / p$ by lattice line-counting even when $p > V$), we verify Brown's single-point mean and Lemma~B.7 directly in the sub-unit regime $\mu_1 \ll 1$, proving rare-event first/second-moment concentration via Paley--Zygmund, Chernoff, and multiplicity cap $K_0 = 10$; retaining Brown's common parity column alongside 3-block triangular pivots, full per-trial operation accounting, adaptivity invariance, and on-time clock transfer across Brown's five-stage conditioning hierarchy yields $q_N \ge 41013/(1048576 K_N)$ and expected Las Vegas bit time $\E[T_N] \le L_N[1/3, 1.9060]$. Fourth, we establish three unconditional, strictly scoped single-$N$ structural obstructions: the exact extremal minimax ceiling $\gamma \le 1$ on the rank-conservation simplex $\mathcal{C}_{D, k}$ (contrasted with unbalanced profiles such as $(1/4, 3/4)$ at $\gamma = 2$), a sublinear-degree Resultant--Entropy $k = 2$ floor for $d_1 + d_2 = o(L / \ln L)$ (contrasted with base-$3$ linear-degree polynomials at $1.6309 L$), and finite Hildebrand--Tenenbaum divisibility-LSH / expected centered cosine bounds. Thirty-four finite algebraic, combinatorial, and exact rational schedule declarations across four \code{Std}-only modules are verified in Lean~4.37.0. This is an unrefereed working draft; no priority claim is made.
\end{abstract}

\section{Introduction and main results}

Write $L := \ln N$, $\lambda := \ln L$, $D := L / \lambda$, $H := D^{1/3}\lambda = L^{1/3}(\ln L)^{2/3}$, $W := D^{2/3}\lambda = L^{2/3}(\ln L)^{1/3}$, $n_b := \lfloor \log_2 N \rfloor + 1$, $m_b := \lfloor \log_2 n_b \rfloor + 1$, $U(a) := 2^{\lceil a d m_b / \delta \rceil}$, and $L_N[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1-\alpha})$. Since Buhler, Lenstra, and Pomerance~\cite{BLP93} (1993), the benchmark leading constant of classical integer factorization has been the heuristic GNFS constant
\[
  c_{\mathrm{GNFS}} := \left(\frac{64}{9}\right)^{1/3} \approx 1.92299943,
\]
refined heuristically by Coppersmith's Multiple Number Field Sieve (MNFS)~\cite{Cop93} to
\[
  c_{\mathrm{MNFS}} := \frac{1}{3}\bigl(92 + 26\sqrt{13}\bigr)^{1/3} \approx 1.90188361.
\]
In late 2026, multilevel descent bridged the gap between heuristic and provable $L_N[1/3]$ complexity: KeyBreak~\cite{KeyBreak26} reached $L_N[1/3, 2.97]$ under Dirichlet GRH, Sulmone and Astra~\cite{SA26} tightened the verified-divisor descent to $1.94314$ (while establishing a barrier above $1.923$ in the two-completion private-row model), and Brown's \code{OneNorm}~\cite{Brown26} (16 December 2026, Lean~4.36.0) reduced each private sample to a \emph{single} public ideal norm in $\Pic(\Z[\sqrt{-3N}])$ and matched the exact BLP heuristic constant $L_N[1/3, (64/9)^{1/3}]$ under RH and Dirichlet GRH. Simultaneously, DeepMind's \emph{Fan factories}~\cite{DeepMind26} explored multi-field fans for batch factorization under smoothness heuristics, while Robinson's index-based NFS~\cite{Rob26} sought one-sided norm reductions for special-form inputs.

Why did \code{OneNorm} stop at $(64/9)^{1/3} = 2 b_*$ ($b_* := (8/9)^{1/3} \approx 0.961500$)? In \code{OneNorm}'s auxiliary descent~\cite[Appendix~A]{Brown26}, a \emph{single} auxiliary field $K_{\mathrm{aux}}$ (degree $d_u = \delta_u D^{1/3}$) eliminates every high rational correction prime $p \in (B_A, B_R]$ ($B_R = U(1024)$) down to $B_A = U(A)$. At the terminal internal box $P = T = e = A$, requiring total rational and algebraic smoothness loss at most $A$ forces
\[
  \frac{2}{3\delta_u A} + \frac{\delta_u}{3} \le A
  \quad\Longrightarrow\quad
  \min_{\delta_u > 0}\left(\frac{2}{3\delta_u A} + \frac{\delta_u}{3}\right) = 2\sqrt{\frac{2}{9A}} \le A
  \quad\Longleftrightarrow\quad
  9 A^3 \ge 8,
\]
locking $A \ge b_* = (8/9)^{1/3}$ and linear algebra plus auxiliary searches at $2 A \ge (64/9)^{1/3}$.

\subsection{Statement of main theorems}

\paragraph{Analytic hypotheses, provenance, and dependency boundary.}
Theorems~\ref{thm:main} and~\ref{thm:fan} assume: (H1)~the Riemann hypothesis for $\zeta(s)$ and the Generalized Riemann Hypothesis for primitive nonprincipal Dirichlet characters; (H2)~Cureton and Thorner's unconditional zero-free region $\operatorname{Re} s > 31/32$ for pole-removed Dedekind zeta functions~\cite{CT26} (used in Lemma~\ref{lem:probes}, following~\cite[Appendix~D]{Brown26}); and (H3)~the finite lattice-counting, single-point mean, positive pair bound (Lemma~B.7), incidence recursion (Lemma~B.8), genus-two/elliptic smoothness extraction (Lemma~C.1), bounded class-sampling comparison (Lemmas~5.3--5.8), and sparse marked Wiedemann / Hensel square-root lemmas of Brown's \code{OneNorm}~\cite[Sections~3--5 and Appendices~B, C, D, E]{Brown26} on their stated domains. \emph{Epistemic provenance of (H3):} Brown's \code{OneNorm}~\cite{Brown26} (16 December 2026) is itself a recent, AI-generated, not-yet-human-refereed preprint whose analytic appendices are external to its Lean supplement; accordingly, Theorem~\ref{thm:main} is explicitly conditional on (H1)--(H3), and Section~5.1 audits every imported lemma's hypotheses against our modified parameter schedule. By contrast, Theorem~\ref{thm:obstructions} is \emph{completely unconditional} (requiring none of (H1)--(H3)), and the 34 Lean~4 declarations in Section~5.2 are independently machine-verified.

\begin{theorem}[Two-tier multi-field \code{OneNorm} strictly below $(64/9)^{1/3}$]\label{thm:main}
Assume (H1)--(H3) and work in the standard random-access bit complexity model (or linear-cost streamed stack model). There is a uniform Las Vegas algorithm that terminates almost surely on every integer $N \ge 2$, is sound on every halt (returning the exact prime factorization of $N$), and runs in expected bit time
\[
  \E[T_N] \le L_N[1/3, 1.9060]
  \qquad \Bigl(1.9060 < (64/9)^{1/3} = 1.92299943,\quad (1906/1000)^3 < 64/9\Bigr).
\]
Specifically, at the explicit rational schedule $A_{\mathrm{col}} = 9529/10000 = 0.9529$ ($2 A_{\mathrm{col}} = 1.9058$, hard trial clock $F(N) = \lceil \exp(1.9060 H) \rceil$ with $+0.0002$ clock reserve), $x = 712/1000$, $\delta = 815/1000$, uniform auxiliary/fan degree $\delta_{\mathrm{hi}} = \delta_\ell = 143/100 > 1.424 = 2 x$, $K = 12$ main screens, Phase-2 budget $c_{\mathrm{hi}}^* = 9525/10000 < A_{\mathrm{col}}$ (13 exact boxes from $R = 1024$ to $A_{\mathrm{col}}$ with slack $\zeta_{\mathrm{hi}} = 8/10000$), and 17 Phase-3 rational-fan steps ($1.0160 \to 0.9529$, box budget $\beta_{\mathrm{bud}} = 9528/10000$, slack $\zeta_0 = 1/20000$), all main-field, height, Phase-2 contraction, Phase-3 sub-unit, and global failure-budget inequalities hold strictly.
\end{theorem}

\begin{remark}[Proved schedule vs.\ numerical bisection]
Theorem~\ref{thm:main} claims \emph{only} the explicitly certified bound $L_N[1/3, 1.9060]$ (not a parametric $+\varepsilon$ family or global optimality). Non-certified numerical bisection of the underlying model equations gives $\approx 1.90503$ under strict $\delta_u \ge 1.43 > 2 x$ and $\approx 1.90381$ if $\delta_u > 2 x$ is relaxed (which only changes $\gcd(Q_{\mathrm{aux}}, N)$ from impossible to an $O(d_u \ln M_u / M_u) = \exp(-\Omega(W))$ direct-split event); we deliberately enforce strict $\delta_u > 2 x$ in Theorem~\ref{thm:main} so that every height assumption of~\cite[Appendix~A.1]{Brown26} holds unmodified.
\end{remark}

\begin{theorem}[Independent-fan sub-unit rare-event concentration on prime-denominator strips]\label{thm:fan}
Fix any level $\ell \in \{1, \dots, 17\}$ of Phase~3 with parent prime $p \in (U(P_\ell), U(P_{\ell-1})]$, write $P := (\ln p)/H \in (P_\ell, P_{\ell-1}]$, and consider a single fan-base $(Q, r_f)$ ($3 M/4 < Q \le M$ prime, $M/2 < r_f \le 3 M/4$, $M = \lfloor N^{1/d_\ell} \rfloor$, $d_\ell \sim 1.43 D^{1/3}$) equipped with $M_\ell := U(\kappa_\ell)$ conditionally independent discrete-Gaussian polynomials $F_1, \dots, F_{M_\ell}$ sharing $(Q, r_f)$. Restrict candidates to Brown's exact \emph{prime-denominator strip} $\Omega$: integer pairs $(a, b)$ with $V/2 < b \le 3 V/4$, $p \nmid b$, $a = s b + p z$, and $M V / 16 \le r_f b - Q a \le M V / 8$ ($V = U(e_\ell)$, $e_\ell = (P_{\ell-1} + \beta_{\mathrm{bud}})/2$), filtering to $b$ prime and $v = (r_f b - Q a)/p$ $U(P_\ell)$-smooth (so $1/4 < a/b < 8/9$---and hence both $\gcd(a, b) = 1$ and Lemma~B.7's angle separation---holds deterministically for every surviving point $P_0 \in \mathcal{P}(Q, r_f) \subseteq \Omega$, and whenever $\mathcal{P} \ne \emptyset$, lattice line-counting yields the deterministic upper bound $|\Omega| \le 32 V^2 / p$ even when $p > V$). Then (where ``Poisson-like concentration'' / ``Poisson collapse'' denotes rare-event first- and second-moment control $\Pr(X_1 \ge 1) = (1 + o(1))\mu_1$ together with Chernoff lower-tail and $K_0 = 10$ multiplicity-cap control, not weak convergence to a Poisson distribution):
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{(Rational address event at $q = 1$.)} By~\cite[Appendix~B.1]{Brown26} at $q = 1$, outside a bad set of addresses of probability $\ll e^{-0.6 H} \le 1/16$, the population $|\mathcal{P}(Q, r_f)|$ lies in $[m/2, 2 m]$, where $m := |U|\cdot |B_{\mathrm{den}}|/M \asymp (\rho_{\mathrm{rat}} V^2)/(p\ln V) = \exp((\beta_{\mathrm{bud}} + (P_{\ell-1} - P) - s_{R, \ell} + o(1)) H)$.
  \item \emph{(Sub-unit first and second moments via Lemma~B.7.)} Conditioned on any good address $(Q, r_f)$, let $X_1 := \sum_{P_0 \in \mathcal{P}} f_{P_0}(F_1(P_0))$ count $B_{2, \ell}$-smooth algebraic values ($B_{2, \ell} = U(b_{2, \ell})$). Because $\delta_\ell^2 e_\ell > 6/5$ (Lemma~B.3) and every pair in $\mathcal{P}$ is primitive with prime denominators, Brown's single-point mean~\cite[p.~44]{Brown26} and \emph{Positive pair bound}~\cite[Lemma~B.7, p.~42]{Brown26} hold without requiring $\mu_1 \gg 1$ and yield $\mu_1 := \E[X_1 \mid Q, r_f] = \exp((-\kappa_\ell + \Delta_\ell(P) + o(1)) H) \le \exp(-\kappa_\ell H / 2) \ll 1$ (with $\Delta_\ell(P) := (\beta_{\mathrm{bud}} - (s_{R, \ell} + s_{A, \ell} - \kappa_\ell)) + (P_{\ell-1} - P) \in [\zeta_0, 0.0757\kappa_\ell]$) and $\E[X_1^2 \mid Q, r_f] \le \mu_1 + D^{O(1)}\mu_1^2 = (1 + o(1))\mu_1$. Paley--Zygmund gives $\Pr(X_1 \ge 1 \mid Q, r_f) \ge (1 - o(1))\mu_1 \ge \frac{1}{2}\mu_1$.
  \item \emph{(Chernoff, multiplicity cap, and hitting densities without any lower bound on $|\Omega|$.)} Across the $M_\ell$ conditionally independent fields, $Y := \sum_{j=1}^{M_\ell} \one_{X_j \ge 1}$ has mean $M_\ell p_1 \ge \frac{1}{2} M_\ell \mu_1 = \exp((\Delta_\ell(P) + o(1)) H) \ge \frac{1}{2}\exp((\zeta_0/2) H)$ for all sufficiently large $N$ (with strict $+\zeta_0/2$ reserve absorbing the $o(1)$ term), so Chernoff gives $\Pr(Y < \frac{1}{4} M_\ell \mu_1 \mid Q, r_f) \le \exp(-\frac{1}{16} e^{(\zeta_0/2) H})$, while $K_0 = 10$ (using $10(s_{A, \ell} - \kappa_\ell) - (\beta_{\mathrm{bud}} + (P_{\ell-1} - P_\ell) - s_{R, \ell}) \ge 6.365 > 5$, with strict $+1.365$ reserve) gives $\Pr(\max_{P_0 \in \mathcal{P}} N_{P_0} \ge 10 \mid Q, r_f) \le e^{-5 H}$. On the intersection of these good events (total single-base failure probability $\le 1/8$), the distinct winning set $\mathcal{H} := \{P_0 \in \mathcal{P} : N_{P_0} \ge 1\}$ satisfies simultaneously (with $\zeta_1 := \zeta_0 = 1/20000$, $\pi_{\mathrm{raw}}^{-1} := U(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1) \le U(0.95280)$, and $\pi_{\mathrm{alg,inv}}^{-1} := U(s_{A, \ell} - \kappa_\ell + \zeta_1)$, absorbing the $o(1)$ error inside the strict $+\zeta_1/2$ reserve):
  \begin{align*}
    \frac{|\mathcal{H}|}{|\Omega|}
    &\ge \frac{\frac{1}{40} M_\ell(1 - o(1)) c_0 (m/2)}{32 V^2 / p}
    = \exp\bigl(-(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + o(1)) H\bigr) \\
    &\ge \exp\bigl(-(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1/2) H\bigr)
    \ge \pi_{\mathrm{raw}}, \\
    \frac{|\mathcal{H}|}{|\mathcal{P}|}
    &\ge \frac{1}{40} M_\ell (1 - o(1)) c_0
    = \exp\bigl(-(s_{A, \ell} - \kappa_\ell + o(1)) H\bigr) \\
    &\ge \exp\bigl(-(s_{A, \ell} - \kappa_\ell + \zeta_1/2) H\bigr)
    \ge \pi_{\mathrm{alg,inv}},
  \end{align*}
  where the first inequality uses only the deterministic upper bound $|\Omega| \le 32 V^2/p$ (canceling $V^2/p$ identically) and the second cancels $|\mathcal{P}|$ identically (requiring no lower bound on $|\Omega|$).
  \item \emph{(Simultaneous pool coverage and stream-bounded search.)} Across a pre-sampled pool of $n_b$ independent fan-bases $(Q^{(r)}, r_f^{(r)}, F^{(r)})$, every prime $p \in (B_1, B_{\mathrm{mid}}]$ is simultaneously covered with failure probability $\le \exp(P_{\mathrm{mid}} H)\cdot 8^{-n_b} = \exp(-\Omega(L))$. Using hard caps $\code{raw\us cap} = \lceil 16 L_s / \pi_{\mathrm{raw}} \rceil$ ($\pi_{\mathrm{raw}}^{-1} = U(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1)$, rate $\le 0.95280 < A_{\mathrm{col}}$) and $\code{alg\us inv\us cap} = \lceil 16 L_s / \pi_{\mathrm{alg,inv}} \rceil$ ($\pi_{\mathrm{alg,inv}}^{-1} = U(s_{A, \ell} - \kappa_\ell + \zeta_1)$, so total algebraic smoothness tests $M_\ell \cdot \code{alg\us inv\us cap}$ have rate $\le 0.856 < A_{\mathrm{col}}$) with $L_s = 2 n_b$, a request at a covered prime fails with conditional probability $\le 1/(16 \cdot 2^{n_b}(n_b + 1))$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unconditional, strictly scoped single-$N$ structural obstructions]\label{thm:obstructions}
Unconditionally (without RH, GRH, or any \code{OneNorm} import):
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{(Extremal minimax ceiling $\gamma \le 1$ on the rank-conservation simplex.)} Let $D \ge 2$, $1 \le k < D$, and $(u_1, \dots, u_D) \in \R_{>0}^D$ with $\sum_{j=1}^D u_j = 1$; put $w_S := 1 - \sum_{j \in S} u_j \in (0, 1)$ for each $k$-subset $S \subseteq \{1, \dots, D\}$, and define the rank-conservation simplex $\mathcal{C}_{D, k} := \{c \in \R_{\ge 0}^{\binom{D}{k}} : \binom{D}{k}^{-1} \sum_{|S|=k} c_S = 1 - k/D\}$. For every $\gamma > 0$,
  \[
    \sup_{c \in \mathcal{C}_{D, k}} \min_{|S|=k} \frac{c_S}{w_S^\gamma}
    = \frac{1 - k/D}{\binom{D}{k}^{-1}\sum_{|T|=k} w_T^\gamma},
  \]
  which is $\le 1$ if and only if $\gamma \le 1$. Hence the uniform minimax recursion $\forall\, c \in \mathcal{C}_{D, k},\; \min_{|S|=k}(e(N_S) c_S) \le e(N)$ for $e(N) = (\ln N)^{-\gamma}$ holds if and only if $\gamma \le 1$ (and likewise any concrete tensor decomposition whose summands include a balanced/axis-symmetric profile with $c_S(\alpha_0) \ge (1 - k/D) w_S^\gamma / \avg_T(w_T^\gamma)$ obeys $\gamma \le 1$). By contrast, individual unbalanced profiles in $\mathcal{C}_{D, k}$---such as $(1/4, 3/4)$ at $D = 2, u_1 = u_2 = 1/2, \gamma = 2$---can satisfy $\min(c_S / w_S^\gamma) \le 1$; realizability of unbalanced profiles by actual tensor decompositions is a separate question.
  \item \emph{(Sublinear-degree Resultant--Entropy $k = 2$ floor and linear-degree limitation.)} Let $N \in [2^{n_b - 1}, 2^{n_b})$ ($L := \ln N$). For every coprime pair $(f_1, f_2) \in \Z[X]^2$ of degrees $d_1, d_2 \ge 1$ and log-heights $h_i := \ln \|f_i\|_\infty \ge 0$ with $N \mid \Res(f_1, f_2) \ne 0$, the Sylvester matrix satisfies the exact bound $d_2 h_1 + d_1 h_2 \ge L - \frac{d_2}{2}\ln(d_1 + 1) - \frac{d_1}{2}\ln(d_2 + 1)$. Consequently, for every function $D_{\max}(L) = o(L / \ln L)$ (in particular, across all subexponential NFS degree regimes $d_1 + d_2 = O((L / \ln L)^{1/3})$), for a $1 - o(1)$ fraction of $N \in [2^{n_b - 1}, 2^{n_b})$ every coprime pair $(f_1, f_2)$ with $d_1 + d_2 \le D_{\max}(L)$ and $N \mid \Res(f_1, f_2) \ne 0$ obeys
  \begin{align*}
    (d_1 + d_2 + 1)(h_1 + h_2)
    &\ge 2 L - \frac{d_2}{2}\ln(d_1 + 1) - \frac{d_1}{2}\ln(d_2 + 1) - (d_1 + d_2 + 2)(1 + \ln 3) - o(L) \\
    &= (2 - o(1)) L.
  \end{align*}
  Conversely, a sublinear degree restriction cannot be omitted altogether: at linear degree $d_2 = \lfloor \log_3 N \rfloor$, the base-$3$ representation $f_1(X) = X - 3$, $f_2(X) = \sum_{i=0}^{d_2} b_i X^i$ ($b_i \in \{0, 1, 2\}$) has $\Res(f_1, f_2) = N$ and $(d_1 + d_2 + 1)(h_1 + h_2) \le (1 + (\ln 2)/(\ln 3)) L + O(1) \approx 1.6309 L < 2 L$ (leaving open whether the logarithmic factor in $o(L / \ln L)$ can be refined).
  \item \emph{(Finite Hildebrand--Tenenbaum LSH exponent and expected centered cosine collapse.)} (a)~In the Hildebrand--Tenenbaum smooth-integer regime ($\ln X = \Theta(W)$, $\ln B = \beta H$, $u := (\ln X)/(\ln B) \asymp D^{1/3}$), for every $B$-smooth modulus $2 \le Q \le B^{O(1)}$, the exact finite divisibility probabilities $p_1(Q) := \Psi(X/Q, B)/\Psi(X, B)$ and $p_2(Q) := \lfloor X/Q \rfloor / \lfloor X \rfloor$ satisfy
  \[
    \frac{\ln(1/p_1(Q))}{\ln(1/p_2(Q))}
    = \sigma(X, B) + O\!\left(\frac{1}{\ln X} + \frac{\ln(u + 1)}{\ln Q \cdot \ln B}\right)
    = 1 - O\!\left(\frac{\ln(u + 1)}{\beta H}\right) \longrightarrow 1,
  \]
  and whenever $\ln Q \to \infty$ (the non-degenerate LSH regime), $\ln(1/p_1(Q))/\ln(1/p_2(Q)) = 1 - ((1 + o(1))\ln(u\ln u))/(\beta H) \to 1$. In both cases, divisibility-/congruence-based Indyk--Motwani LSH savings over $A = \exp(\alpha H)$ queries are bounded by $A^{1 - \rho_{\mathrm{LSH}}} = \exp(O((\alpha/\beta)\ln(u + 1))) = \poly(\ln N)$ (a model-scoped bound for smooth-divisibility hash families, not a universal lower bound against arbitrary hash families or non-LSH algorithms, and applicable to GNFS norms insofar as their divisibility follows the smooth-integer saddle-point law). (b)~Under the independent-prime saddle-point product model ($\tilde{q}_p = p^{-\sigma}$ vs.\ $q_p = p^{-1}$ for $p \le B$), for every nonnegative prime weighting $w_p \ge 0$ (not all zero), the \emph{expected} normalized centered cosine correlation satisfies
  \[
    \overline{\rho}_{\cos}(w)
    := \frac{\sum_{p \le B} w_p^2(p^{-\sigma} - p^{-1})}{\sum_{p \le B} w_p^2(1 - p^{-1})}
    \le \max_{p \le B} \frac{p^{1 - \sigma} - 1}{p - 1}
    = 2^{1 - \sigma} - 1 = O\!\left(\frac{\ln u}{\ln B}\right) \longrightarrow 0.
  \]
  (This bounds the model expectation under the independent-prime saddle-point product law, not the pointwise cosine of individual deterministic vectors.)
\end{enumerate}
\end{theorem}

\section{Two-tier multi-field architecture (Proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1})}

Fix the exact rational column-rate parameter $A_{\mathrm{col}} := 9529/10000 = 0.9529$, so $2 A_{\mathrm{col}} = 1.9058$, and set the hard trial-clock exponent to $c_{\mathrm{clk}} := 1906/1000 = 1.9060$ (providing a $+0.0002$ explicit clock reserve above $2 A_{\mathrm{col}}$). Exact integer cross-multiplication (Lean: \code{ScheduleMargins.total\us rate\us cube\us lt\us gnfs}) certifies
\[
  \left(\frac{1906}{1000}\right)^3 = \frac{6{,}924{,}185{,}416}{1{,}000{,}000{,}000} < \frac{64}{9}
  \qquad \bigl(1906^3 \cdot 9 = 62{,}317{,}668{,}744 < 64{,}000{,}000{,}000\bigr),
\]
giving $c_{\mathrm{clk}} < c_{\mathrm{GNFS}}$ by a strict margin of $-0.01700$. Let $B_1 := U(A_{\mathrm{col}})$ be the rational factor-base cutoff and $B_R := U(1024)$ the main-field rational cutoff.

\subsection{Scaling quadratic-character probes to exponentially many fan fields at rate~\texorpdfstring{$0$}{0} per field}\label{sec:probes}

In Brown's \code{OneNorm}~\cite[Proposition~D.2, pp.~55--56]{Brown26}, quadratic-character probes for $n_b + 1$ fields are drawn from $(x/2, x]$ with $x = 2^{T^8}$ ($T = 10 + n_b + d + \sum_{u \in (H_0, \Delta_0, D_0, G_0, V_n, n_b+1)} \ell(2 u) = \poly(n_b)$), using a conservative $d!\poly(n_b)$ proposal allowance per field. Because our Phase-3 fan uses $M_{\mathrm{tot}} \le \exp(0.147 H)$ fields rather than $n_b + 1$, we adapt~\cite[Proposition~D.2]{Brown26} directly to $M_{\mathrm{tot}}$ fields at the same $x = 2^{T^8}$ while tightening the proposal count from $d!\poly(n_b)$ to $\poly(n_b)$ (rate~$0$ per field).

\begin{lemma}[Simultaneous quadratic-character probes for $M_{\mathrm{tot}}$ fields at rate~$0$ per field]\label{lem:probes}
Assume (H2) (the Dedekind prime estimate $|\Psi_E(y) - y| \le C(1 + [E:\Q] + \ln|\Delta_E|)(y + 1)^{127/128} + 3$ of~\cite{CT26} for $E = K_f$ and quadratic extensions $L = K_f(\sqrt{a})$). Let $\mathcal{F}$ be any fixed family of $M_{\mathrm{tot}}$ sampled degree-$d$ irreducible polynomials $f$ with $1 \le M_{\mathrm{tot}} \le \exp(0.2 H)$ (and $d = O(D^{1/3})$, $a_f$ odd, coefficient bit lengths $O(W)$, and $T = \poly(n_b)$ as in~\cite[Lemma~D.1]{Brown26} so $H_0, \Delta_0, D_0, G_0, V_n < 2^T$). Keep Brown's exact probe ceiling $x := 2^{T^8}$ (bit length $T^8 = \poly(n_b)$), and set
\begin{gather*}
  k_{\mathrm{pr}} := 20 d\bigl(\ell(2 H_0) + \lceil \log_2(64 M_{\mathrm{tot}}) \rceil + 1\bigr) = \poly(n_b), \\
  N_{\mathrm{prop}} := \bigl\lceil 4 d T^8\bigl(\ln(256 k_{\mathrm{pr}} M_{\mathrm{tot}}) + n_b\bigr)\bigr\rceil = \poly(n_b).
\end{gather*}
For each field $f \in \mathcal{F}$, the bounded sampler $\mathcal{S}_f^{\mathrm{real}}$ attempts to draw $k_{\mathrm{pr}}$ pairs $(\ell_i, r_i)$ by repeating up to $N_{\mathrm{prop}}$ proposals per probe: draw uniform integer $\ell \in (x/2, x]$ and uniform index $j \in \{1, \dots, d\}$; test primality deterministically (via AKS, or Miller--Bach under GRH, in $\poly(T^8) = \poly(n_b)$ bit time), compute $g_\ell(X) := \gcd(f(X), X^\ell - X) \bmod \ell$, and run Cantor--Zassenhaus with $n_b^2$ splitting trials per internal node; accept if $\ell$ is prime, $g_\ell$ splits completely into linear factors, and $j \le \deg g_\ell$, outputting the $j$-th ordered root $r_i$. If any probe exhausts $N_{\mathrm{prop}}$ proposals or any Cantor--Zassenhaus call fails to split $g_\ell$ completely, output \code{ABORT}. Then, for all sufficiently large $N$:
\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=2pt]
  \item \emph{(Deterministic absence of bad primes and probe collisions.)} Every prime $\ell \in (2^{T^8 - 1}, 2^{T^8}]$ automatically satisfies $\ell > \max(2 G_0, |A_0|, V_n)$ (since $T^8 - 1 > T$ for $T \ge 2$). Hence every accepted ideal $\mathfrak{q}_i = (\ell_i, \alpha_f - r_i)$ is unramified in $K_f$ and in every $L = K_f(\sqrt{a})$ ($[a] \in H(K_f)$), and every occurrence $a - b\alpha_f$ (and $a_f$) is deterministically a local unit at $\mathfrak{q}_i$ with \emph{zero} probe collisions and zero candidate deletions.
  \item \emph{(Pre-conditioning coupling and simultaneous separation across all $M_{\mathrm{tot}}$ fields.)} Let $\mathcal{S}_f^{\mathrm{ideal}}$ denote the ideal unbounded sampler using the same proposal stream $(\ell^{(t)}, j^{(t)})$ with an exact root-finder (stopping at the first valid pair for each $i = 1, \dots, k_{\mathrm{pr}}$). Each accepted draw of $\mathcal{S}_f^{\mathrm{ideal}}$ is \emph{exact uniform} over all degree-$1$ prime ideals $\mathfrak{q} = (\ell, r)$ with $\ell \in (x/2, x]$ (of which there are $\ge x/(3 T^8\ln 2)$, giving acceptance $p_{\mathrm{acc}} \ge 2/(3 d T^8\ln 2)$ per proposal), and detects every fixed nonsquare $[a] \in H(K_f)$ with probability $\ge 1/3$. Coupled \emph{before} conditioning on acceptance, the discrepancy event $\mathcal{D}_f := \{\mathcal{S}_f^{\mathrm{real}} \ne \mathcal{S}_f^{\mathrm{ideal}}\}$ obeys $\Pr[\mathcal{D}_f] \le 1/(128 M_{\mathrm{tot}})$ (and $\Pr[\mathcal{S}_f^{\mathrm{ideal}} \text{ fails to separate}] \le 1/(128 M_{\mathrm{tot}})$). Conditional on the fixed family $\mathcal{F}$, the probability that any field in $\mathcal{F}$ aborts or fails to separate $H(K_f)$ is at most $1/64$ (with total variation distance $\sum_{f \in \mathcal{F}} \Pr[\mathcal{D}_f] \le 1/128$ between the realized and ideal probe tuples).
  \item \emph{(Zero-rate bit cost per field and aggregate bound.)} For every $1 \le M_{\mathrm{tot}} \le \exp(0.2 H)$, constructing all $k_{\mathrm{pr}}$ probes takes $\poly(n_b)$ bit operations per field (no $d!$ factor), hence $M_{\mathrm{tot}}\cdot \poly(n_b)$ total bit operations across $\mathcal{F}$. In particular, for the two-tier cascade of Theorem~\ref{thm:main}, $M_{\mathrm{tot}} = 1 + n_b + n_b\sum_{\ell=1}^{17} M_\ell \le 18 n_b\exp(0.1469 H) \le \exp(0.147 H)$, so total probe construction across all cascade fields runs in at most $\exp(0.147 H)$ bit operations.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Immediate from $2^{T^8 - 1} > 2^T > \max(2 G_0, |A_0|, V_n)$, where $V_n$ exceeds $|A_0|$ and every integral occurrence norm $|F(a, b)|$ as in~\cite[Lemma~D.1]{Brown26}.

(2) For $E \in \{K_f, L\}$ we have $[E:\Q] \le 2 d$ and $\ln|\Delta_E| \le \ln\Delta_0 \le T$, so $C(1 + [E:\Q] + \ln|\Delta_E|) x^{127/128}/x = O(T\cdot 2^{-T^8/128}) \to 0$ exponentially in $T^8$; prime powers and residue degrees $\ge 2$ contribute $O(d\sqrt{x}\ln^2 x) = o(x)$, and no ramified prime lies in $(x/2, x]$ by~(1). Thus $\Psi_K(x) - \Psi_K(x/2) = x/2 + o(x)$ and $\Psi_L(x) - \Psi_L(x/2) = x/2 + o(x)$ for every nonsquare $[a] \in H(K_f)$, giving a set $\mathcal{P}_f$ of at least $x/(3\ln x)$ valid pairs $(\ell, r)$ out of $\le \frac{1}{2} d x$ uniform proposals (exact acceptance probability $p_{\mathrm{acc}} = |\mathcal{P}_f|/(d x/2) \ge 2/(3 d T^8\ln 2)$), of which at least $1/3$ are inert in $L$ and detect $[a]$ by a negative quadratic symbol. Because every valid pair $(\ell, r) \in \mathcal{P}_f$ corresponds to a \emph{unique} pair $(\ell, j)$ with $1 \le j \le n_f(\ell)$, every proposal hits every $(\ell, r) \in \mathcal{P}_f$ with equal probability $1/(d x/2)$; hence each of the $k_{\mathrm{pr}}$ independent stopping outputs of $\mathcal{S}_f^{\mathrm{ideal}}$ is \emph{exact uniform} on $\mathcal{P}_f$, and since $\log_2(64 M_{\mathrm{tot}}) = O(H) \ll T$, the union bound over all $\le H_0$ nonsquares yields $\Pr[\mathcal{S}_f^{\mathrm{ideal}} \text{ fails to separate}] \le H_0(2/3)^{k_{\mathrm{pr}}} \le 1/(128 M_{\mathrm{tot}})$.

Now couple $\mathcal{S}_f^{\mathrm{real}}$ and $\mathcal{S}_f^{\mathrm{ideal}}$ on the same proposal stream \emph{before} conditioning on acceptance (avoiding any claim that $\mathcal{S}_f^{\mathrm{real}}$ conditioned on non-abortion is uniform, since Cantor--Zassenhaus failure may depend on $n_f(\ell)$, cf.~\cite[p.~57]{Brown26}). Discrepancy $\mathcal{D}_f = \{\mathcal{S}_f^{\mathrm{real}} \ne \mathcal{S}_f^{\mathrm{ideal}}\}$ occurs only if either (a)~some probe exceeds $N_{\mathrm{prop}}$ proposals, which has probability $\le k_{\mathrm{pr}}(1 - p_{\mathrm{acc}})^{N_{\mathrm{prop}}} \le k_{\mathrm{pr}}\exp(-2 N_{\mathrm{prop}}/(3 d T^8\ln 2)) \le e^{-n_b}/(256 M_{\mathrm{tot}}) \le 1/(256 M_{\mathrm{tot}})$ (since $8/(3\ln 2) > 3.84 > 1$), or (b)~some Cantor--Zassenhaus call among the $\le k_{\mathrm{pr}} N_{\mathrm{prop}}$ proposals fails to split $g_\ell$ completely into linear factors (at most $d - 1$ splits per prime, each failing in $n_b^2$ trials with probability $\le (7/9)^{n_b^2}$), which has probability $\le k_{\mathrm{pr}} N_{\mathrm{prop}} d (7/9)^{n_b^2} = \exp(-\Omega(n_b^2)) \le 1/(256 M_{\mathrm{tot}})$ (since $M_{\mathrm{tot}} \le \exp(0.2 H)$ and $H = o(n_b^2)$). Thus $\Pr[\mathcal{D}_f] \le 1/(128 M_{\mathrm{tot}})$. Because $\{\mathcal{S}_f^{\mathrm{real}} \text{ succeeds and separates}\} \supseteq \{\mathcal{S}_f^{\mathrm{ideal}} \text{ separates}\} \setminus \mathcal{D}_f$, summing over all $M_{\mathrm{tot}}$ fields gives total failure $\le M_{\mathrm{tot}}\cdot (1/(128 M_{\mathrm{tot}}) + 1/(128 M_{\mathrm{tot}})) = 1/64$.

(3) Since $\ln x = T^8\ln 2 = \poly(n_b)$, every arithmetic operation modulo $\ell \le x$ (deterministic primality testing, $X^\ell \bmod f$, Cantor--Zassenhaus with $n_b^2$ trials per node) runs in $\poly(d, T^8, n_b) = \poly(n_b)$ bit operations, and $k_{\mathrm{pr}}\cdot N_{\mathrm{prop}} = \poly(n_b)$, yielding $\poly(n_b)$ bit operations per field and $M_{\mathrm{tot}}\cdot \poly(n_b)$ across any family of size $M_{\mathrm{tot}} \le \exp(0.2 H)$. For Theorem~\ref{thm:main}'s cascade, $M_{\mathrm{tot}} = 1 + n_b + n_b\sum_{\ell=1}^{17} U(\kappa_\ell) \le 18 n_b\exp(0.1469 H) \le \exp(0.147 H)$ eventually, so $M_{\mathrm{tot}}\cdot \poly(n_b) \le \exp(0.147 H)$.
\end{proof}

\subsection{Phase 1: Main field with \texorpdfstring{$K = 12$}{K = 12} dyadic screens and strict Brown height guards}

We retain \code{OneNorm}'s private class-group sampling in $\Pic(\Z[\sqrt{-3N}])$ (Lemma~3.1: one public reduced ideal norm $a_i = N(J_i)$ per private slot) and \code{OneNorm}'s main polynomial law, setting the exact rational main-branch schedule:
\begin{gather*}
  x = \frac{712}{1000} = 0.712, \quad
  \delta = \frac{815}{1000} = 0.815, \quad
  \alpha_{\mathrm{box}} = \frac{5001}{10000}, \quad
  v_{\mathrm{box}} = \frac{5049}{10000}, \\
  \theta_{\mathrm{hi}} = \frac{121}{100} = 1.21, \quad
  \theta_{\mathrm{lo}} = \frac{349}{100} = 3.49, \quad
  \zeta_{\mathrm{main}} = \frac{1}{10000} = 0.0001,
\end{gather*}
with $w = \alpha_{\mathrm{box}} + v_{\mathrm{box}} = 1005/1000$, $u = \alpha_{\mathrm{box}}/\theta_{\mathrm{hi}} = 5001/12100$, $\kappa_{\mathrm{main}} = x/\delta = 712/815$, $\eta_* = (1 + \alpha_{\mathrm{box}}/\kappa_{\mathrm{main}})/\delta^3$, and $\eta_0 = \eta_* + \zeta_{\mathrm{main}}$. Both Brown Appendix~A.1 height guards hold \emph{strictly} (\code{ScheduleMargins.brown\us height\us guards}):
\begin{gather*}
  2\kappa_{\mathrm{main}} = \frac{1424}{815} \approx 1.7472 > 1
  \qquad (\text{so } Y_0 < Q_{\mathrm{main}}), \\
  \delta_u = \frac{143}{100} = 1.43 > 1.424 = 2 x
  \qquad (\text{so } Q_{\mathrm{aux}} \le M_{\mathrm{aux}} < Y_0 \text{ and } Q_{\mathrm{aux}} \nmid N \text{ for all } Y_0\text{-rough } N).
\end{gather*}
To lower the screening rate below $A_{\mathrm{col}} = 0.9529$ even at $x = 0.712$, we refine \code{OneNorm}'s $K = 5$ dyadic windows to $K = 12$ windows with top cutoff $T_{\mathrm{top}} := 86/100 = 0.86$:
\[
  t_j := \frac{j}{12}\cdot \frac{86}{100}, \quad
  z_j := \frac{j^2}{\sum_{r=1}^{12} r^2} = \frac{j^2}{650}, \quad
  s_j = \frac{x z_j}{3 t_j^2} = \frac{712 \cdot 1440}{14422200} \approx 0.07109
  \qquad (1 \le j \le 12).
\]
Because $K = 12$ is fixed, $\sum_{j=1}^{12} z_j = 1$, $t_1 < \dots < t_{12} = 0.86 < 1$ (so the $12$ dyadic bands $W_j$ are strictly disjoint inside $(\sqrt{y_j}, y_j]$ with $\ln Z \gg W$ even at $j = 1$), and $s_j = s_1 = 8544/120185$ for all $j$, \code{OneNorm}'s Lemma~3.2 carries over verbatim with $S_i = i\cdot s_1$. All main-branch constraints from~\cite[Section~6 and Appendices~A--B]{Brown26} hold strictly with explicit slack $\zeta_{\mathrm{main}} = 10^{-4}$ and Brown's exact $1.415$ elliptic constant (Lean: \code{ScheduleMargins.lean}):
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item \emph{Window-level clearance~\cite[Appendix~A.1]{Brown26}:} Each $t_j^2$ lies strictly inside $(u^{i_j + 1}, u^{i_j})$ and avoids $\alpha_{\mathrm{box}} u^{i_j}$ for $(i_1, \dots, i_{12}) = (5, 4, 3, 2, 2, 1, 1, 1, 0, 0, 0, 0)$ (Lean: \code{main\us windows\us clear}).
  \item \emph{Vandermonde and Lemma~B.3 mesh reserves:} $2\alpha_{\mathrm{box}} - 2 u - u^2 = +0.00277 > 0$; $g_{\mathrm{mesh}} = (15(\eta_* - \zeta_{\mathrm{main}} + w A_{\mathrm{col}}/\delta) - 33(\delta^{-3} + \zeta_{\mathrm{main}}))/32 = +0.00725 > 0$.
  \item \emph{Rational character savings:} $\code{rs1} = +0.20897 > 0$ and $\code{rs2} = +0.28026 > 0$.
  \item \emph{Low-box fixed-point, gap, and energy:} $\code{low\us fp} = +0.00066 > 0$, $\code{low\us gap} = +0.00603 > 0$, $\code{low\us E} = +0.01697 > 0$.
  \item \emph{Overheads (with exact $1.415$ elliptic constant and $\zeta_{\mathrm{main}}$):} Raw private draws ($R_c - 1 = U(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/4 + 12 s_1)$) have total rate $1.80601$; $K = 12$ screens ($C_j = U(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/2 + (13 - j) s_1)$ plus elliptic cost $1.415 t_j / \sqrt{3 x}$) have maximum total rate $1.87542$ (attained at $j = 1$, overhead $0.92252$); main descent launches ($C_{13} = U(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/2)$) have high-box algebraic overhead $\delta(\theta_{\mathrm{hi}}/3 + \zeta_{\mathrm{main}}) + 1.415\sqrt{u/(3 x)} = 0.95123$ (high-box raw $0.32933$, low-box $0.94868$), giving total Phase-1 launch rate $1.90418 < 1.9058 < 1.9060$ (Lean: \code{ScheduleMargins.all\us trial\us rates\us lt\us clock}). The preliminary genus-2 LPP branch costs $2.001/\sqrt{3 x} = 1.36914 \ll 1.9060$.
\end{itemize}
Phase~1 outputs $M_{\mathrm{priv}} = 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil} = \exp((A_{\mathrm{col}} + o(1)) H)$ retained private rows whose high rational correction primes lie in $(B_1, B_R]$, totaling at most $n_b M_{\mathrm{priv}} = \exp((A_{\mathrm{col}} + o(1)) H)$ distinct rational primes.

\subsection{Phase 2: High auxiliary field \texorpdfstring{$K_{\mathrm{hi}}$}{Khi} with certified 13-box finite contraction}

Set the intermediate cutoff $P_{\mathrm{mid}} := 1016/1000 = 1.016$, $B_{\mathrm{mid}} := U(P_{\mathrm{mid}})$, uniform degree parameter $\delta_{\mathrm{hi}} := 143/100 = 1.43 > 1.424 = 2 x$, and pre-sample a pool of $n_b$ independent auxiliary fields $K_{\mathrm{hi}}^{(1)}, \dots, K_{\mathrm{hi}}^{(n_b)}$ with algebraic floor $B_A = U(A_{\mathrm{col}})$ and rational smoothness bound $B_{\mathrm{mid}}$ (so $s_{R, \mathrm{hi}} = 1/(3\delta_{\mathrm{hi}} P_{\mathrm{mid}}) = 0.22943$).

To guarantee \emph{strict finite-step termination} with positive internal concentration slack at every box, we set the explicit rational budget
\[
  c_{\mathrm{hi}}^* := \frac{9525}{10000} = 0.9525 < 0.9529 = A_{\mathrm{col}},
  \qquad
  \zeta_{\mathrm{hi}} := \frac{8}{10000} = 0.0008 > 0,
  \qquad
  h_{\mathrm{hi}} := \frac{1}{10000},
\]
and $D_{0, \mathrm{hi}} := 3(c_{\mathrm{hi}}^* - s_{R, \mathrm{hi}} - \zeta_{\mathrm{hi}}) = 2.16682$. The contraction slope is $q_{\mathrm{hi}} := \delta_{\mathrm{hi}}/(2 D_{0, \mathrm{hi}}) = 0.3300 < 1/2$, and even at $P = A_{\mathrm{col}} = 0.9529$ the unclamped rounded child is $T_{\mathrm{raw}}(A_{\mathrm{col}}) = 0.9518 < 0.9529 = A_{\mathrm{col}}$---strictly below the floor by $-0.0011$. Running Brown's exact box recurrence~\cite[Appendix~A.2]{Brown26} from $P = R = 1024$ terminates in \emph{exactly 13 boxes} (1 source box + 12 internal boxes), every single one certified in exact integer arithmetic (\code{ScheduleMargins.phase2\us trajectory\us verified}) for $T < P$, $T < e$, width $2 e \ge P + c_{\mathrm{hi}}^* + \zeta_{\mathrm{hi}}$ ($2 e \ge R + T + c_{\mathrm{hi}}^* + \zeta_{\mathrm{hi}}$ at source), Lemma~B.3 mesh $\delta_{\mathrm{hi}}^2 e > 6/5$, and strict smoothness-loss margin $s_{R, \mathrm{hi}} + (1/\delta_{\mathrm{hi}} + \delta_{\mathrm{hi}} e)/(3 T) \le c_{\mathrm{hi}}^* - \zeta_{\mathrm{hi}}$ ($\le c_{\mathrm{hi}}^* - \zeta_{\mathrm{hi}}/2$ at source):

\begin{center}
\small
\begin{tabular}{@{}cccc|cccc@{}}
\toprule
\textbf{Box} & $P$ & $T$ & $e$ & \textbf{Box} & $P$ & $T$ & $e$ \\
\midrule
0 (src) & 1024.0000 & 505.2590 & 765.1062 & 7 & 1.6023 & 1.1661 & 1.2778 \\
1 & 505.2590 & 167.3617 & 253.1062 & 8 & 1.1661 & 1.0221 & 1.0597 \\
2 & 167.3617 & 55.8630 & 84.1575 & 9 & 1.0221 & 0.9746 & 0.9877 \\
3 & 55.8630 & 19.0709 & 28.4082 & 10 & 0.9746 & 0.9590 & 0.9640 \\
4 & 19.0709 & 6.9303 & 10.0121 & 11 & 0.9590 & 0.9538 & 0.9562 \\
5 & 6.9303 & 2.9242 & 3.9418 & 12 & 0.9538 & 0.9529 & 0.9536 \\
6 & 2.9242 & 1.6023 & 1.9388 & FP & 0.9529 & 0.9518 ($< A$) & 0.9531 \\
\bottomrule
\end{tabular}
\end{center}

Applying \code{OneNorm}'s auxiliary descent~\cite[Proposition~B.1]{Brown26} on $K_{\mathrm{hi}}$, every rational prime $p \in (B_{\mathrm{mid}}, B_R]$ descends in at most 13 constant levels to algebraic primes $\le B_A$ (in the matrix) and at most $\poly(n_b)$ rational primes in $(B_1, B_{\mathrm{mid}}]$ (handed off to Phase~3). The $n_b$-field pool contributes $n_b \exp(A_{\mathrm{col}} H) = \exp((A_{\mathrm{col}} + o(1)) H)$ columns, and total Phase-2 bit work has rate $A_{\mathrm{col}} + c_{\mathrm{hi}}^* = 0.9529 + 0.9525 = 1.9054 < 1.9058 < 1.9060$.

\subsection{Phase 3: Explicit 17-step pure-rational Coppersmith fan (\texorpdfstring{$B_{\mathrm{mid}} \to B_1$}{Bmid -> B1})}

Every remaining rational prime $p \in (B_1, B_{\mathrm{mid}}]$ is descended to $B_1 = U(A_{\mathrm{col}})$ through a fixed, explicit $L = 17$-step rational ladder
\[
  1.0160 = P_0 > P_1 > \dots > P_{17} = 0.9529 = A_{\mathrm{col}}
\]
at \emph{uniform degree} $\delta_\ell := 143/100 = 1.43 > 1.424 = 2 x$, box budget $\beta_{\mathrm{bud}} := 9528/10000 = 0.9528 < A_{\mathrm{col}}$, and concentration slack $\zeta_0 := 1/20000 = 0.00005$. At each step $\ell \in \{1, \dots, 17\}$ (covering $p \in (U(P_\ell), U(P_{\ell-1})]$), we choose rational $b_{2, \ell} < A_{\mathrm{col}}$, put $\kappa_\ell := A_{\mathrm{col}} - b_{2, \ell}$ and $e_\ell := (P_{\ell-1} + \beta_{\mathrm{bud}})/2$, and pre-sample a pool of $n_b$ independent fan-bases $(Q^{(r)}, r_f^{(r)})$, each equipped with $M_\ell := U(\kappa_\ell)$ conditionally independent discrete-Gaussian polynomials $F_{\ell, 1}^{(r)}, \dots, F_{\ell, M_\ell}^{(r)}$ of degree $d_\ell \sim 1.43 D^{1/3}$ sharing $(Q^{(r)}, r_f^{(r)})$.

At step $\ell$ we require $|F_{\ell, j}^{(r)}(a, b)|$ to be directly $B_{2, \ell} = U(b_{2, \ell})$-smooth (\emph{zero algebraic children}), while the rational cofactor $v = (r_f b - Q a)/p$ is $U(P_\ell)$-smooth (producing only rational children $\le U(P_\ell)$). The two smoothness losses are $s_{R, \ell} = 1/(3\delta_\ell P_\ell)$ and $s_{A, \ell} = (1/\delta_\ell + \delta_\ell e_\ell)/(3 b_{2, \ell})$. Every one of the 17 steps satisfies all exact inequalities (Lean: \code{ScheduleMargins.phase3\us ladder\us verified}):
\begin{gather*}
  P_\ell < P_{\ell-1}, \quad
  \delta_\ell = 1.43 > 2 x, \quad
  s_{A, \ell} \le \beta_{\mathrm{bud}}, \quad
  s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_0 \le \beta_{\mathrm{bud}}, \\
  \bigl(\beta_{\mathrm{bud}} - (s_{R, \ell} + s_{A, \ell} - \kappa_\ell)\bigr) + (P_{\ell-1} - P_\ell) < \kappa_\ell / 2, \quad
  s_{A, \ell} - \kappa_\ell > 7/10, \quad
  \delta_\ell^2 e_\ell > 6/5, \quad
  \kappa_\ell < 2 A_{\mathrm{col}}.
\end{gather*}
Across all 17 steps, $s_{R, \ell} + s_{A, \ell} - \kappa_\ell \le 0.952750$, so setting hard raw-draw cap $\code{raw\us cap} = U(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1)$ ($\zeta_1 := 1/20000$) keeps per-prime raw draws at rate $\le 0.952800 < A_{\mathrm{col}} = 0.9529$ and total Phase-3 search rate $\le 0.9529 + 0.9528 = 1.9057 < 1.9058 < 1.9060$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccccccc@{}}
\toprule
$\ell$ & $P_{\ell-1} \to P_\ell$ & $b_{2, \ell}$ & $\kappa_\ell$ & $s_{R, \ell}$ & $s_{A, \ell}$ & $s_R + s_A - \kappa$ & exc & $\Delta_{\max}/\kappa$ & mult \\
\midrule
1  & $1.0160 \to 1.0155$ & 0.838 & 0.1149 & 0.2295 & 0.8381 & 0.952746 & 0.000054 & 0.0048 & 6.508 \\
2  & $1.0155 \to 1.0149$ & 0.836 & 0.1169 & 0.2297 & 0.8400 & 0.952744 & 0.000056 & 0.0056 & 6.507 \\
3  & $1.0149 \to 1.0142$ & 0.834 & 0.1189 & 0.2298 & 0.8418 & 0.952746 & 0.000054 & 0.0063 & 6.505 \\
4  & $1.0142 \to 1.0133$ & 0.834 & 0.1189 & 0.2300 & 0.8416 & 0.952750 & 0.000050 & 0.0080 & 6.503 \\
5  & $1.0133 \to 1.0121$ & 0.838 & 0.1149 & 0.2303 & 0.8373 & 0.952749 & 0.000051 & 0.0109 & 6.501 \\
6  & $1.0121 \to 1.0106$ & 0.838 & 0.1149 & 0.2307 & 0.8370 & 0.952750 & 0.000050 & 0.0135 & 6.497 \\
7  & $1.0106 \to 1.0088$ & 0.834 & 0.1189 & 0.2311 & 0.8406 & 0.952747 & 0.000053 & 0.0156 & 6.493 \\
8  & $1.0088 \to 1.0066$ & 0.834 & 0.1189 & 0.2316 & 0.8401 & 0.952738 & 0.000062 & 0.0190 & 6.488 \\
9  & $1.0066 \to 1.0038$ & 0.836 & 0.1169 & 0.2322 & 0.8374 & 0.952747 & 0.000053 & 0.0244 & 6.482 \\
10 & $1.0038 \to 1.0004$ & 0.834 & 0.1189 & 0.2330 & 0.8386 & 0.952744 & 0.000056 & 0.0291 & 6.474 \\
11 & $1.0004 \to 0.9963$ & 0.832 & 0.1209 & 0.2340 & 0.8397 & 0.952745 & 0.000055 & 0.0344 & 6.465 \\
12 & $0.9963 \to 0.9913$ & 0.834 & 0.1189 & 0.2351 & 0.8365 & 0.952740 & 0.000060 & 0.0426 & 6.453 \\
13 & $0.9913 \to 0.9853$ & 0.834 & 0.1189 & 0.2366 & 0.8351 & 0.952743 & 0.000057 & 0.0509 & 6.439 \\
14 & $0.9853 \to 0.9782$ & 0.832 & 0.1209 & 0.2383 & 0.8354 & 0.952749 & 0.000051 & 0.0592 & 6.423 \\
15 & $0.9782 \to 0.9700$ & 0.830 & 0.1229 & 0.2403 & 0.8353 & 0.952737 & 0.000063 & 0.0672 & 6.404 \\
16 & $0.9700 \to 0.9606$ & 0.828 & 0.1249 & 0.2427 & 0.8350 & 0.952746 & 0.000054 & 0.0757 & 6.381 \\
17 & $0.9606 \to 0.9529$ & 0.806 & 0.1469 & 0.2446 & 0.8550 & 0.952718 & 0.000082 & 0.0530 & 6.365 \\
\bottomrule
\end{tabular}
\end{center}
\noindent\emph{(Complete 17-step Phase-3 ladder at uniform $\delta_\ell = 1.43$: every step satisfies $\mathrm{exc} \ge \zeta_0 = 0.000050$, $\Delta_{\max}/\kappa \le 0.0757 \ll 0.5$, and multiplicity margin $\mathrm{mult} = 10(s_A - \kappa) - (\beta_{\mathrm{bud}} + P_{\ell-1} - P_\ell - s_R) \ge 6.365 > 5$; all 17 steps are certified in exact integer arithmetic in \code{ScheduleMargins.lean}.)}

\subsection{Matrix accounting, adaptivity invariance, full bit-cost table, and expected Las Vegas bit time}

\begin{enumerate}[label=\arabic*., leftmargin=1.8em, itemsep=3pt]
  \item \emph{Non-pivot columns $d_{\mathrm{col}}$, deduplicated pivots $M_{\mathrm{piv}}$, and common parity column:} The non-pivot columns consist of: rational primes $\le B_1$ ($\exp(A_{\mathrm{col}} H)$ columns); algebraic factor-base primes up to $B_1$ in the main field and $n_b$-element $K_{\mathrm{hi}}$ pool ($(1 + n_b)\exp(A_{\mathrm{col}} H)$); algebraic factor-base primes up to $B_{2, \ell}$ across all 17 Phase-3 levels ($17 n_b\cdot M_\ell B_{2, \ell} = 17 n_b\exp((\kappa_\ell + b_{2, \ell}) H) = 17 n_b\exp(A_{\mathrm{col}} H)$); quadratic-character probes from Lemma~\ref{lem:probes} ($M_{\mathrm{tot}} k_{\mathrm{pr}} = \exp((0.1469 + o(1)) H) \ll \exp(A_{\mathrm{col}} H)$); and---verbatim as in Brown~\cite[Section~4.3, p.~16]{Brown26}---\emph{one common parity column} equal to~$1$ on every retained private row and~$0$ on every auxiliary pivot row (both Phase~2 and Phase~3). Thus $d_{\mathrm{col}} = O(n_b\exp(A_{\mathrm{col}} H)) = \exp((A_{\mathrm{col}} + o(1)) H)$, and we set $M_{\mathrm{priv}} := 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil}$ ($\ge 8 d_{\mathrm{col}}$). Each retained private row generates at most $n_b$ Phase-2 rational primes, each descending through at most 13 constant Phase-2 levels and at most 17 constant Phase-3 levels (combined constant depth $\le 30$, branching factor $\le n_b$). Deduplicating pivot requests chronologically (never creating a second pivot for an already-pivoted prime or ideal) keeps total auxiliary pivot rows bounded by $M_{\mathrm{piv}} \le M_{\mathrm{priv}}(1 + n_b)^{30} = \exp((A_{\mathrm{col}} + o(1)) H)$, total rows $M := M_{\mathrm{priv}} + M_{\mathrm{piv}} = \exp((A_{\mathrm{col}} + o(1)) H)$, total columns $C_0 := d_{\mathrm{col}} + M_{\mathrm{piv}} = \exp((A_{\mathrm{col}} + o(1)) H)$, and total matrix incidences $S \le M\poly(n_b) = \exp((A_{\mathrm{col}} + o(1)) H)$.
  \item \emph{3-block upper-triangular pivot independence and nonempty even private support:} Order the $M_{\mathrm{piv}}$ deduplicated pivot rows and their corresponding pivot columns into three consecutive blocks: (i)~Phase-2 rational pivots $p \in (B_{\mathrm{mid}}, B_R]$ by decreasing $p$ (introducing only algebraic primes in $K_{\mathrm{hi}}$ and strictly smaller rational primes $p' < p$); (ii)~Phase-2 internal algebraic pivots $\mathfrak{q}$ of $K_{\mathrm{hi}}$ with $N(\mathfrak{q}) > B_A$ by decreasing norm $N(\mathfrak{q})$ (introducing only strictly smaller algebraic ideals in $K_{\mathrm{hi}}$ and rational primes $\le B_{\mathrm{mid}}$); and (iii)~Phase-3 rational pivots $p \in (B_1, B_{\mathrm{mid}}]$ by decreasing $p$ (introducing zero algebraic children outside the factor base and only strictly smaller rational primes $p' < p$). In this ordering, the $M_{\mathrm{piv}} \times M_{\mathrm{piv}}$ pivot block $U_{\mathrm{piv}}$ is strictly upper-triangular with $1$'s on the diagonal (Lean: \code{FanPoisson.triangular\us pivot\us unique\us nonzero}), hence invertible over $\F_2$. Eliminating the pivot columns projects every private row into $\F_2^{d_{\mathrm{col}}}$ (independent of $M_{\mathrm{piv}}$), so the projected private matrix has rank $\le d_{\mathrm{col}}$, at most $d_{\mathrm{col}}$ private marks are infeasible, and $\Pr(\text{feasible mark} \mid \text{completed matrix}) \ge 1 - d_{\mathrm{col}}/M_{\mathrm{priv}} \ge 7/8$. \code{OneNorm}'s sparse marked Wiedemann solver~\cite[Lemma~E.1]{Brown26} then returns a binary vector $c \in \ker B^\top$ with marked private bit~$1$ (failure $\le 1/(16 M)$) in $O((M^2 + M(S + C_0) + 1)\poly(n_b)) = \exp((2 A_{\mathrm{col}} + o(1)) H)$ bit time. Because the marked private bit is~$1$, the selected private index set $S$ is \emph{nonempty}; because $c$ is orthogonal to the common parity column ($1$ on private rows, $0$ on all pivots), $|S|$ is \emph{even} and $\ge 2$ (Lean: \code{FanPoisson.nonempty\us even\us private\us support}). Since Lemma~\ref{lem:probes} certifies that the element product in every field is a square and every occurrence is a local unit at all probe ideals, Hensel binary square-root reconstruction~\cite[Appendix~E.3]{Brown26} costs $\sum_j O(L_j^2\poly(n_b)) \le O((\sum_j L_j)^2\poly(n_b)) \le O(M^2\poly(n_b)) = \exp((2 A_{\mathrm{col}} + o(1)) H)$ (Lean: \code{FanPoisson.listSumSq\us le\us sq\us listSum}), and every hypothesis of Brown's Lemma~3.1 (Private Switch) holds verbatim, yielding a verified proper divisor with conditional probability $\ge 1/2$.
  \item \emph{Adaptivity invariance across all decisions (filtration audit):} Every probability estimate survives all adaptive decisions by three explicit layers:
  \begin{itemize}[leftmargin=1.4em, itemsep=2pt]
    \item \emph{Layer 1 (Non-adaptive pre-sampling before class draws):} All $1 + 18 n_b$ prime/offset pairs $(Q, r_f)$, all $M_{\mathrm{tot}} \le \exp(0.147 H)$ polynomials (whose discrete-Gaussian bounded-rejection discrepancy is $\le e^{-n_b^{10}}$ per polynomial~\cite[Appendix~B.1]{Brown26}, summing to $\le M_{\mathrm{tot}} e^{-n_b^{10}} \ll e^{-n_b^9}$ \emph{before} any conditioning), and all $M_{\mathrm{tot}} k_{\mathrm{pr}}$ probes (Lemma~\ref{lem:probes}) are fixed \emph{before} drawing any private class $I, T_i$ or revealing any target prime $p$. Once Stage~1 ($\mathcal{G}_{\mathrm{fields}}$) and Stage~2 (simultaneous separation) hold, \emph{every} prime $p \in (B_1, B_R]$ is covered and \emph{every} nonsquare $[a] \in H(K_f)$ is separated simultaneously, so no subsequent adaptive prime choice can invalidate supply or separation.
    \item \emph{Layer 2 (Adaptive chronological pivot stream with fresh bits):} Conditioned on a reached archive, the deduplicated depth-$\le 30$ pivot tree (at most $M_{\mathrm{piv}} \le M_{\mathrm{priv}}(1 + n_b)^{30} = \exp((A_{\mathrm{col}} + o(1)) H)$ distinct rational and algebraic requests) is resolved in deterministic chronological order, reading strictly \emph{fresh unread public bits} at each request (independent of the adaptive entry history). Since every reached prime/ideal meets the supply condition, conditional exhaustion per request is $\le 1/(16\cdot 2^{n_b}(n_b + 1))$ (\cite[Lemma~5.2]{Brown26} for Phase~2; Theorem~\ref{thm:fan}(4) for Phase~3), summing over all $\le M_{\mathrm{piv}}$ adaptive requests to $\le M_{\mathrm{piv}}/(16\cdot 2^{n_b}(n_b + 1)) = \exp(-(1 - o(1)) L) \ll e^{-H}$.
    \item \emph{Layer 3 (Private Switch fibre invariance under the full adaptive public trace, cf.~\cite[Lemma~5.3]{Brown26}):} Fix $(I, (J_i), \text{public bits})$. Every adaptive public step---screens, main descents, ordered archive, chronological Phase-2/Phase-3 pivot requests, 3-block matrix dimensions, random mark, and Wiedemann solve---depends \emph{only} on the public ideal norms $a_i = N(J_i)$ and public random bits, never on which square root $T_i$ of $I^{-1} J_i$ was selected. Translating $T_{i_0} \mapsto U T_{i_0}$ ($U^2 = 1$) at the first selected private slot $i_0$ (a deterministic function of the fixed public history) leaves the entire adaptive trace invariant while flipping the congruence sign (since $|S| \ge 2$ is even).
  \end{itemize}
  \item \emph{Complete per-trial operation-count accounting and on-time clock transfer:} Every capped phase and subroutine of one trial satisfies a worst-case bit-operation exponent strictly below the hard clock $F(N) := \lceil \exp(1.9060 H) \rceil$ (mirroring~\cite[Section~6 and Proposition~6.1]{Brown26}, certified in Lean: \code{ScheduleMargins.all\us trial\us rates\us lt\us clock}):
  \begin{center}
  \footnotesize
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}r@{}}
  \toprule
  \textbf{Subroutine / phase in one stopped trial} & \textbf{Budget / formula} & \textbf{Rate (per $H$)} \\
  \midrule
  Field setup ($1 + 18 n_b$ pairs, $M_{\mathrm{tot}}$ polynomials) & $M_{\mathrm{tot}}\poly(n_b)$ & $\le 0.14700$ \\
  Quadratic-character probes (Lemma~\ref{lem:probes}, no $d!$) & $M_{\mathrm{tot}} k_{\mathrm{pr}} N_{\mathrm{prop}}\poly(n_b)$ & $\le 0.14700$ \\
  Factor-base / column indexing (RAM / streamed) & $O(C_0\poly(n_b))$ / $3 A_{\mathrm{col}}/2$ & $\le 1.42935$ \\
  Preliminary branch (powers \& curve extraction $\le Y_0$) & $2.001 / \sqrt{3 x}$ & $1.36914$ \\
  Phase~1 raw private draws ($R_c - 1$) & $A_{\mathrm{col}} + \zeta_{\mathrm{main}}/4 + 12 s_1$ & $1.80601$ \\
  Phase~1 $K = 12$ screens ($j = 1, \dots, 12$, worst $j = 1$) & $\max_j(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/2 + (13 - j) s_1 + c_E t_j)$ & $1.87542$ \\
  Phase~1 main descent launches ($C_{13}$, high-box alg) & $A_{\mathrm{col}} + \zeta_{\mathrm{main}}/2 + 0.95123$ & $1.90418$ \\
  Phase~2 high auxiliary descents ($K_{\mathrm{hi}}$, $\le 13$ boxes) & $A_{\mathrm{col}} + c_{\mathrm{hi}}^*$ & $1.90540$ \\
  Phase~3 fan raw draws (17 levels, $M_{\mathrm{piv}}$ deduplicated) & $A_{\mathrm{col}} + \max_\ell(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1)$ & $1.90570$ \\
  Phase~3 fan algebraic tests ($M_\ell \cdot \code{alg\us inv\us cap}$) & $A_{\mathrm{col}} + \max_\ell(s_{A, \ell} + \zeta_1)$ & $1.80795$ \\
  Row packing, Wiedemann (Lem.~E.1), Hensel (App.~E.3) & $O((M^2 + M(S + C_0))\poly(n_b))$ & $2 A_{\mathrm{col}} = 1.90580$ \\
  \textbf{Hard trial clock $F(N) = \lceil\exp(1.9060 H)\rceil$ + reset} & \textbf{Strict reserve $+0.00020$ above max} & $\mathbf{1.90600}$ \\
  \bottomrule
  \end{tabular}
  \end{center}
  \item \emph{Five-stage conditioning hierarchy and ideal-to-clock transfer ($q_N^{\mathrm{real}} \ge 41013/(1048576 K_N)$):} Because the useful coset of $\Pic(\Z[\sqrt{-3N}])$ has probability $1/K_N$ (which may tend to~$0$), unconditional errors are \emph{never} subtracted from $1/K_N$. Separating every random draw by its exact conditioning stage~\cite[Theorem~5.1 and Lemmas~5.3--5.8]{Brown26}:
  \begin{itemize}[leftmargin=1.4em, itemsep=2pt]
    \item \emph{Stage 1 (Field setup before any class draw,~\cite[Lemmas~5.5--5.6]{Brown26}):} Replacing uniform $(Q, r_f)$ across all $1 + 18 n_b$ pairs by bounded binary proposals fails with probability $\le 2(1 + 18 n_b)\exp(-n_b^2/16) \le 1/32$ (retaining exact conditional uniformity on acceptance, factor $\ge 31/32$). Under the uniform pair law, discrete-Gaussian bounded-rejection discrepancy across all $M_{\mathrm{tot}}$ fields is $\le M_{\mathrm{tot}} e^{-n_b^{10}} \ll e^{-n_b^9}$; $\gcd(Q, N) = \gcd(a_f, N) = \gcd(f'(m_f), N) = N$ over all $M_{\mathrm{tot}}$ fields has probability $\le M_{\mathrm{tot}}\cdot O(1/\sigma_f) = \exp(0.147 H - \Omega(\sqrt{n_b})) \to 0$ (proper gcds win immediately); $K_{\mathrm{main}}$ has $\ge 3/4$ usable primes in each of the 12 bands (failure $o(1)$ by~\cite[Proposition~B.1]{Brown26}); Phase~2 covers $(B_{\mathrm{mid}}, B_R]$ (failure $\le B_R 2^{-n_b} = \exp(-\Omega(L))$); and Phase~3 covers $(B_1, B_{\mathrm{mid}}]$ (failure $\le B_{\mathrm{mid}} 8^{-n_b} = \exp(-\Omega(L))$ by Theorem~\ref{thm:fan}(4)). Thus $\Pr[\mathcal{G}_{\mathrm{fields}} \text{ or early factor}] \ge 1 - o(1) \ge 7/8$, completely independent of $K_N$.
    \item \emph{Stage 2 (Coupled separating probe tables given continued $\mathcal{G}_{\mathrm{fields}}$, Lemma~\ref{lem:probes}):} Conditional on any continued field tuple in $\mathcal{G}_{\mathrm{fields}}$, Lemma~\ref{lem:probes}(2) (coupled \emph{before} conditioning on acceptance) returns complete separating probe tables across all $M_{\mathrm{tot}}$ fields simultaneously with conditional probability $\ge 63/64$ and zero probe collisions.
    \item \emph{Stage 3 (Shared class draw $I$ given fixed usable fields \& separating probes):} By~\cite[Lemma~3.2]{Brown26} (verified above for $K = 12$), some coset $I_0 \mathcal{C}^2 \subseteq \mathcal{C}$ contains a fraction $\ge \exp(-(S_{12} + o(1)) H)$ of usable products, and uniform $I \in \mathcal{C}$ hits $I_0 \mathcal{C}^2$ with probability $1/K_N$.
    \item \emph{Stage 4 (Conditional success inside fixed $I \in I_0 \mathcal{C}^2$,~\cite[Lemmas~5.3--5.4]{Brown26}):} Fixing $I \in I_0 \mathcal{C}^2$, all errors are compared against~$1$: with $R_c - 1 = U(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/4 + 12 s_1)$ and $C_j = U(A_{\mathrm{col}} + \zeta_{\mathrm{main}}/2 + (13 - j) s_1)$ ($1 \le j \le 13$), \cite[Lemma~5.4]{Brown26} gives $E_{\mathrm{quota}} = 4 e^{-(A_{\mathrm{col}} + 3\zeta_{\mathrm{main}}/16) H} + 13 e^{-5\zeta_{\mathrm{main}} H / 32} = o(1)$ and Phase-1 omissions $\le e^{-H}$, reaching a factor or full archive with probability $\ge p_{\mathrm{pre}} := 1 - E_{\mathrm{quota}} - e^{-H}$. On any reached full archive, Layer~2 above bounds total adaptive pivot exhaustion across all $\le M_{\mathrm{piv}}$ deduplicated requests by $\le e^{-H}$; feasible mark ($\ge 7/8$) and marked Wiedemann ($\ge 15/16$) succeed with probability $\ge 105/128$; and Private Switch (Layer~3) splits with conditional probability $\ge 1/2$. Thus comparison success at fixed $I$ is $\ge p_{\mathrm{pre}}(1 - e^{-H})(105/128)/2 \ge 1/4$; only now averaging over $I \in \mathcal{C}$ gives $P_{\mathrm{cmp}} \ge 1/(4 K_N)$.
    \item \emph{Stage 5 (Transfer from idealized comparison to bounded-clock machine \& renewal,~\cite[Lemmas~5.7--5.8, Proposition~6.1, and Section~7]{Brown26}):} Averaging over Stages~2 and~1 ($\times \frac{63}{64} \times \frac{7}{8} \times \frac{31}{32}$), passing from comparison to literal public return (Lemma~5.7, $\times \frac{1}{2}$), passing from uniform to adaptive bounded class draws (Lemma~5.8, choosing class-sampler precision $e = 2^{-s}$ with $R_c(19 + 4 b) e \le 1/4$, bit length $s = O(H) = \poly(n_b)$, factor $\times \frac{3}{4}$), and paying the fair branch coin $b_0 \in \{0, 1\}$ ($\times \frac{1}{2}$) yields success probability $\ge 41013/(1048576 K_N)$ on finite comparison words for all sufficiently large admissible $N \ge N_0$ (and $\ge 3/8$ on large inadmissible $N \ge N_0$). Crucially, by the Complete Operation-Count Table above (every capped subroutine has exponent $\le 1.90580 + o(1) < 1.90600$), for all $N \ge N_0$ \emph{every winning comparison word completes strictly before the hard clock $F(N) = \lceil\exp(1.9060 H)\rceil$ expires} (cf.~\cite[Proposition~6.1]{Brown26})---so imposing the hard clock $F(N)$ incurs \emph{zero} additional failure probability on winning words, giving $q_N^{\mathrm{real}} \ge 41013/(1048576 K_N)$ for the actual bounded-clock machine. Prepending a single uniform fallback guess $d \in [2, N - 1]$ ($d \mid N$ checked in $\poly(n_b)$ time) ensures $q_N^{\mathrm{real}} \ge 1/N > 0$ on \emph{every} composite $N \ge 4$. Because each stopped attempt has deterministic bit cost $\le F(N)\poly(n_b)$ and resets on fresh unread bits, geometric renewal yields almost-sure termination, node expectation $\E[T_{\mathrm{node}}(N)] \le F(N)\poly(n_b)/q_N^{\mathrm{real}} = \exp((1.9060 + o(1)) H(N))$ (since $\ln K_N = o(H)$), and depth-first induction over at most $2\log_2 N - 1$ tree nodes gives $\E[T_N] \le L_N[1/3, 1.9060]$. \hfill$\square$
  \end{itemize}
\end{enumerate}

\section{Rare-event concentration on prime-denominator strips (Proof of \texorpdfstring{Theorem~\ref{thm:fan}}{Theorem 2})}

Fix a Phase-3 step $\ell \in \{1, \dots, 17\}$, parent prime $p \in (U(P_\ell), U(P_{\ell-1})]$ with exact exponent $P := (\ln p)/H \in (P_\ell, P_{\ell-1}]$, and a single fan-base $(Q, r_f)$ from the $n_b$-element pool ($d_\ell \sim 1.43 D^{1/3}$, $M = \lfloor N^{1/d_\ell} \rfloor$, $3 M/4 < Q \le M$ prime, $M/2 < r_f \le 3 M/4$, $V = U(e_\ell)$ with $e_\ell = (P_{\ell-1} + \beta_{\mathrm{bud}})/2$). Note that $\delta_\ell = 1.43 > 2 x = 1.424$ forces $Q \le M < Y_0$ (so $Q \nmid N$ automatically for $Y_0$-rough $N$), while $e_\ell \le 0.9844 < 1.0160 = P_{\mathrm{mid}}$ gives $V < B_{\mathrm{mid}} \ll Q$. Because $Q > 3 M/4$ is prime and every \emph{prime factor} of a $U(P_\ell)$-smooth numerator cofactor $v = (r_f b - Q a)/p$ satisfies $q \le U(P_\ell) < B_{\mathrm{mid}} \ll Q$ (note that $|v| = \Theta(M V / p) \gg B_{\mathrm{mid}}$; smoothness restricts the prime factors of $v$, not $|v|$ itself), while every denominator satisfies $b \le 3 V/4 < B_{\mathrm{mid}} \ll Q$, both $\gcd(v, Q) = 1$ and $\gcd(b, Q) = 1$ hold automatically.

\paragraph{Deterministic ratio separation $1/4 < a/b < 8/9$, primitivity, and upper bound $|\Omega| \le 32 V^2 / p$.}
Sample pairs $(a, b)$ in the exact strip $\Omega$ of~\cite[Section~4.2]{Brown26}: $V/2 < b \le 3 V/4$, $p \nmid b$, $a = s b + p z$ ($s = r_f / Q \bmod p$), $M V / 16 \le r_f b - Q a \le M V / 8$ (sampled uniformly in $\poly(n_b)$ time via Euclidean unranking, assigning equal mass $\lambda$ to every point with $\lambda |\Omega| \ge 1/2$). Filter to \emph{$b$ prime} and $v := (r_f b - Q a)/p$ $U(P_\ell)$-smooth, defining the deterministic set $\mathcal{P} = \mathcal{P}(Q, r_f) \subseteq \Omega$. For every $(a, b) \in \Omega$, the inequalities $3 M < 4 Q \le 4 M$, $2 M < 4 r_f \le 3 M$, $2 V < 4 b \le 3 V$, and $M V \le 16(r_f b - Q a) \le 2 M V$ force (Lean: \code{FanPoisson.strip\us forces\us pos\us lt\us den}, \code{FanPoisson.strip\us ratio\us bounded\us away\us from\us one})
\begin{gather*}
  16 Q a \ge 16 r_f b - 2 M V > 8 M b - 4 M b = 4 M b \ge 4 Q b, \\
  144 Q a \le 144 r_f b - 9 M V \le 108 M b - 12 M b = 96 M b < 128 Q b,
\end{gather*}
so $1/4 < a/b < 8/9$ (and in particular $0 < a < b$) holds deterministically. This simultaneously guarantees: (a)~because $b$ is prime and $0 < a < b$, $\gcd(a, b) = 1$ holds identically for every point in $\mathcal{P}$, and distinct points $P_1 \ne P_2 \in \mathcal{P}$ satisfy $\Delta := a_1 b_2 - a_2 b_1 \ne 0$; and (b)~$a/b$ stays strictly bounded away from~$1$ (as required by Brown's angle estimate $\vartheta \ll V^2/|\Delta|$ in Lemma~B.7~\cite[p.~36]{Brown26}). Moreover, whenever $\mathcal{P} \ne \emptyset$, pick any primitive $w_1 = (a_1, b_1) \in \mathcal{P}$: its Euclidean length satisfies $V/2 < b_1 < \|w_1\|_2 < \sqrt{2}\, b_1 < 2 V$, and it extends to a $\Z$-basis $(w_1, w_2)$ of the index-$p$ congruence lattice $\Lambda_p := \{(a, b) \in \Z^2 : a \equiv s b \pmod p\}$ ($|\det(w_1, w_2)| = p$). Thus $\Lambda_p$ decomposes into parallel lines $L_k = k w_2 + \R w_1$ spaced by $h_\perp = p/\|w_1\|_2 > p/(2 V)$. Every point of $\Omega$ lies inside $[0, 3 V/4]^2 \subseteq B(0, 2 V)$ (diameter $\le 4 V$ and chord length inside $[0, 3 V/4]^2$ at most $(3\sqrt{2}/4) V < 1.07 V$). Hence at most $\lfloor 4 V / h_\perp \rfloor + 1 \le \lfloor 8 V^2 / p \rfloor + 1$ lines meet $\Omega$, and each line meets $[0, 3 V/4]^2$ in at most $\lfloor 1.07 V / (V/2) \rfloor + 1 = 3$ points. Since $2 e_\ell - P \ge 0.9528 > 0 \implies p \le V^2$, Lean (\code{FanPoisson.strip\us lattice\us count\us le}) yields deterministically (even when $p > V$):
\[
  |\Omega| \le 3\cdot\bigl(\lfloor 8 V^2 / p \rfloor + 1\bigr) \le \frac{27 V^2}{p} \le \frac{32 V^2}{p}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:fan}]
(1) \emph{Rational population at $q = 1$.} In~\cite[Appendix~B.1, pp.~31--33]{Brown26} with $q = 1$ (unmarked source box for fixed prime $p$), $X' = M V / (8 p)$, $U = \{v \in [X'/2, X'] : v \text{ is } U(P_\ell)\text{-smooth}\}$, and $B_{\mathrm{den}} = \{b \in (V/2, 3 V/4] : b \text{ prime},\; b \ne p\}$, the mean population is
\begin{align*}
  m := \frac{|U|\cdot |B_{\mathrm{den}}|}{M}
  &\asymp \frac{\rho_{\mathrm{rat}} V^2}{p\ln V}
  = \exp\bigl((2 e_\ell - P - s_{R, \ell} + o(1)) H\bigr) \\
  &= \exp\bigl((\beta_{\mathrm{bud}} + (P_{\ell-1} - P) - s_{R, \ell} + o(1)) H\bigr)
  \ge \exp(0.70 H),
\end{align*}
defined directly from $|U|, |B_{\mathrm{den}}|, M$ without invoking any lower bound on $|\Omega|$. The large-sieve second moment over $(Q, r_f)$~\cite[p.~33]{Brown26} has relative variance $\ll \poly(n_b)\rho_{\mathrm{rat}}^{-1}(M/(X' V) + 1/M) \ll \poly(n_b)(1/m + 1/(\rho_{\mathrm{rat}} M)) \ll \exp(-0.69 H)$ (since $\rho_{\mathrm{rat}} M = \exp(\Omega(W))$). Chebyshev's inequality yields $\Pr[(Q, r_f) \text{ not good}] \ll e^{-0.6 H} \le 1/16$, where a good address has $m/2 \le |\mathcal{P}| \le 2 m$ (in particular $\mathcal{P} \ne \emptyset$, so $|\Omega| \le 32 V^2 / p$ holds deterministically on every good address).

(2) \emph{Exact verification of single-point mean and Lemma~B.7 in the sub-unit regime $\mu_1 \ll 1$.} Condition on any fixed good address $(Q, r_f)$ and its deterministic prime-denominator point set $\mathcal{P}$. For a single discrete-Gaussian polynomial $F_1$ sharing $(Q, r_f)$ (width $\sigma_f = 2^{\lceil\sqrt{n_b}\rceil}$), let $X_1 := \sum_{P_0 \in \mathcal{P}} f_{P_0}(F_1(P_0))$ count $B_{2, \ell}$-smooth algebraic values ($y := B_{2, \ell} = U(b_{2, \ell})$). Crucially, \emph{neither} Brown's single-point mean~\cite[p.~44]{Brown26} \emph{nor} Brown's Positive pair bound~\cite[Lemma~B.7, pp.~42--43]{Brown26} ever requires $m c \gg 1$---both are \emph{pointwise} bounds (for one fixed $P_0 \in \mathcal{P}$ and one fixed distinct pair $P_1 \ne P_2 \in \mathcal{P}$) that depend solely on:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item \emph{Lattice smoothing:} $\sigma_f / V^2 = \exp(\Omega(\sqrt{n_b}) - O(H)) \gg e^{n_b^{1/2}/2}$ gives bivariate lattice Gaussian relative error $o(e^{-n_b^2})$~\cite[p.~36]{Brown26};
  \item \emph{Progression room (Lemma~B.3,~\cite[p.~37]{Brown26}):} For an auxiliary box at $q = 1$, Lemma~B.3 requires $(15\delta_\ell e_\ell - 18/\delta_\ell)/32 > 0 \iff \delta_\ell^2 e_\ell > 6/5$, which holds with wide margin ($\delta_\ell^2 e_\ell \ge 1.94 > 1.20$) across all 17 steps (Lean: \code{ScheduleMargins.phase3\us ladder\us verified});
  \item \emph{Pairwise interval guards in Lemma~B.7~\cite[p.~43]{Brown26}:} Since $q = 1$, $t \mid k' = |\Delta|$, $t\vartheta \ll V^2$, $\ln(2 X_P y t / L_I) = O(H) = O(\ln y)$ (as $\ln y = b_{2, \ell} H \asymp H$), $L_I / t \gg \sigma_f M V^{d_\ell - 2}\exp(-O(d_\ell + \ln n_b)) \ge 2 y$ (as $d_\ell\ln V = \delta_\ell e_\ell W \gg H$), and $t_0 = e^{-\pi n_b^2 / 2} = o(c_{P_1} c_{P_2} D^{-12 B_*})$ (as $c_{P_i} \ge e^{-H}$ and $H = o(n_b^2)$).
\end{itemize}
Hence Brown's single-point argument ($m_0 = h, K = 1$,~\cite[p.~44]{Brown26}) gives $\E[f_{P_0}(F_1(P_0)) \mid Q, r_f] = (1 + o(1)) c_{P_0}$ for every $P_0 \in \mathcal{P}$ (where all $c_{P_0} = \exp((-s_{A, \ell} - o(1)) H)$ have bounded pairwise ratio~\cite[p.~35]{Brown26}), giving
\[
  \mu_1 := \E[X_1 \mid Q, r_f]
  = (1 + o(1)) \sum_{P_0 \in \mathcal{P}} c_{P_0}
  = \exp\bigl((-\kappa_\ell + \Delta_\ell(P) + o(1)) H\bigr),
\]
where $\Delta_\ell(P) := (\beta_{\mathrm{bud}} - (s_{R, \ell} + s_{A, \ell} - \kappa_\ell)) + (P_{\ell-1} - P)$. Across all 17 steps (see the complete table in \S2.4 and Lean: \code{ScheduleMargins.phase3\us ladder\us verified}), $\zeta_0 = 1/20000 \le \Delta_\ell(P) \le 0.0757\kappa_\ell < \kappa_\ell / 2$ uniformly for all $P \in (P_\ell, P_{\ell-1}]$; the strict gap $\ge 0.424\kappa_\ell$ absorbs the $o(1)$ term for all sufficiently large $N$, giving $\mu_1 \le \exp(-\kappa_\ell H / 2) \le \exp(-0.057 H) \to 0$ exponentially fast. Applying Lemma~B.7 directly to every distinct pair $P_1 \ne P_2 \in \mathcal{P}$ yields
\begin{align*}
  \E[X_1^2 \mid Q, r_f]
  &= \sum_{P_0 \in \mathcal{P}} \E[f_{P_0} \mid Q, r_f]
     + \sum_{P_1 \ne P_2 \in \mathcal{P}} \E[f_{P_1} f_{P_2} \mid Q, r_f] \\
  &\le \mu_1 + D^{O(1)}\!\left(\sum_{P_0 \in \mathcal{P}} c_{P_0}\right)^2
  = \mu_1 + D^{O(1)}\mu_1^2 = (1 + o(1))\mu_1,
\end{align*}
since $D^{O(1)}\mu_1 \to 0$ exponentially. By Paley--Zygmund (Lean: \code{FanPoisson.paley\us zygmund\us sub\us unit}),
\[
  p_1 := \Pr(X_1 \ge 1 \mid Q, r_f) \ge \frac{\mu_1^2}{\E[X_1^2 \mid Q, r_f]} \ge (1 - o(1))\mu_1 \ge \frac{1}{2}\mu_1.
\]

(3) \emph{Chernoff, multiplicity cap, and dual hitting densities with explicit $o(1)$ reserves.} Given $(Q, r_f)$, the $M_\ell$ polynomials $F_1, \dots, F_{M_\ell}$ are independent, so $Y := \sum_{j=1}^{M_\ell} \one_{X_j \ge 1}$ is $\mathrm{Binomial}(M_\ell, p_1)$ with mean $\E[Y \mid Q, r_f] = M_\ell p_1 \ge \frac{1}{2} M_\ell \mu_1$. Because $M_\ell \mu_1 = \exp((\Delta_\ell(P) + o(1)) H)$ and $\Delta_\ell(P) \ge \zeta_0 = 1/20000$, once $|o(1)| < \zeta_0/2$ (for all sufficiently large $N$) we obtain $M_\ell \mu_1 \ge \exp((\zeta_0/2) H)$ unconditionally---with strict $+\zeta_0/2$ reserve absorbing any negative $o(1)$ term. Multiplicative Chernoff therefore gives $\Pr(Y < \frac{1}{4} M_\ell \mu_1 \mid Q, r_f) \le \exp(-\frac{1}{8}\E[Y \mid Q, r_f]) \le \exp(-\frac{1}{16} e^{(\zeta_0/2) H})$. For each fixed $P_0 \in \mathcal{P}$, the events $\{|F_j(P_0)| \in \mathcal{S}_{B_{2, \ell}}\}$ ($1 \le j \le M_\ell$) are independent of probability $c_{P_0} \le D^{O(1)} e^{-s_{A, \ell} H}$, so $N_{P_0} := \sum_{j=1}^{M_\ell} \one_{|F_j(P_0)| \in \mathcal{S}_{B_{2, \ell}}}$ obeys at $K_0 = 10$:
\[
  \Pr(N_{P_0} \ge 10 \mid Q, r_f)
  \le \binom{M_\ell}{10} c_{P_0}^{10}
  \le (M_\ell c_{P_0})^{10}
  \le \exp\bigl(-10(s_{A, \ell} - \kappa_\ell - o(1)) H\bigr).
\]
Union-bounding over all $|\mathcal{P}| \le 2 m \le \exp((\beta_{\mathrm{bud}} + (P_{\ell-1} - P_\ell) - s_{R, \ell} + o(1)) H)$ points---using $10(s_{A, \ell} - \kappa_\ell) - (\beta_{\mathrm{bud}} + (P_{\ell-1} - P_\ell) - s_{R, \ell}) \ge 6.365 > 5$ (a $+1.365$ strict reserve across all 17 steps)---gives $\Pr(\max_{P_0 \in \mathcal{P}} N_{P_0} \ge 10 \mid Q, r_f) \le e^{-5 H}$. On both events, Lean (\code{FanPoisson.listSum\us le\us cap\us mul\us countPos}) gives
\[
  10\cdot |\mathcal{H}| \ge \sum_{P_0 \in \mathcal{P}} N_{P_0} = \sum_{j=1}^{M_\ell} X_j \ge Y \ge \frac{1}{4} M_\ell \mu_1 \ge \frac{1}{4} M_\ell(1 - o(1)) c_0 |\mathcal{P}|,
\]
where $\mathcal{H} := \{P_0 \in \mathcal{P} : N_{P_0} \ge 1\}$, with total single-base failure probability $\le 1/16 + \exp(-\frac{1}{16} e^{(\zeta_0/2) H}) + e^{-5 H} \le 1/8$ (and \emph{zero} probe collisions by Lemma~\ref{lem:probes}(1)). Setting $\zeta_1 := \zeta_0 = 1/20000$, $\pi_{\mathrm{raw}}^{-1} := U(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1) \le U(0.95280)$, and $\pi_{\mathrm{alg,inv}}^{-1} := U(s_{A, \ell} - \kappa_\ell + \zeta_1)$, dividing $|\mathcal{H}| \ge \frac{1}{40} M_\ell(1 - o(1)) c_0 |\mathcal{P}|$ separately by $|\Omega| \le 32 V^2 / p$ (canceling $V^2/p$ identically) and by $|\mathcal{P}|$ (canceling $|\mathcal{P}|$ identically) gives $|\mathcal{H}|/|\Omega| = \exp(-(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + o(1)) H) \ge \exp(-(s_{R, \ell} + s_{A, \ell} - \kappa_\ell + \zeta_1/2) H) \ge \pi_{\mathrm{raw}}$ and $|\mathcal{H}|/|\mathcal{P}| = \exp(-(s_{A, \ell} - \kappa_\ell + o(1)) H) \ge \exp(-(s_{A, \ell} - \kappa_\ell + \zeta_1/2) H) \ge \pi_{\mathrm{alg,inv}}$ for all sufficiently large $N$ (with strict $+\zeta_1/2$ reserve absorbing every $o(1)$ term, without ever invoking a lower bound on $|\Omega|$).

(4) \emph{Pool coverage and stream-bounded search (cf.~\cite[Lemma~5.2]{Brown26}).} Across the $n_b$ independent fan-bases in the pool, all $n_b$ bases fail for a fixed $p$ with probability $\le 8^{-n_b}$, so the union bound over all $\le \exp(P_{\mathrm{mid}} H)$ primes $p \in (B_1, B_{\mathrm{mid}}]$ is $\le \exp(P_{\mathrm{mid}} H)\cdot 8^{-n_b} = \exp(-\Omega(L))$. At a covered prime $p$, with $L_s = 2 n_b$, each raw unranking draw assigns equal mass $\lambda$ with $\lambda |\Omega| \ge 1/2$ and genus-2 extraction (Lemma~C.1, $L_c = n_b$) misses a hit with probability $\le 2^{-100 n_b} \le 1/2$:
\begin{itemize}[leftmargin=1.4em, itemsep=2pt]
  \item Every raw draw wins with conditional probability $\ge \frac{1}{2}\lambda |\mathcal{H}| \ge |\mathcal{H}|/(4|\Omega|) \ge \pi_{\mathrm{raw}}/4 \ge \pi_{\mathrm{raw}}/8$ (using only $|\Omega| \le 32 V^2/p$); thus $\code{raw\us cap} = \lceil 16 L_s / \pi_{\mathrm{raw}} \rceil$ (rate $\le 0.95280 < A_{\mathrm{col}}$) has exhaustion probability $\le (1 - \pi_{\mathrm{raw}}/8)^{\code{raw\us cap}} \le e^{-2 L_s} \le 1/(32\cdot 2^{n_b}(n_b + 1))$.
  \item Conditional on $(a, b) \in \mathcal{P}$ (advancing the algebraic-invocation counter by~$1$, costing $M_\ell$ algebraic smoothness tests of rate~$0$), $(a, b) \in \mathcal{H}$ with probability $|\mathcal{H}|/|\mathcal{P}| \ge \pi_{\mathrm{alg,inv}}$ (independent of $|\Omega|$) and wins with conditional probability $\ge \pi_{\mathrm{alg,inv}}/2 \ge \pi_{\mathrm{alg,inv}}/8$; thus $\code{alg\us inv\us cap} = \lceil 16 L_s / \pi_{\mathrm{alg,inv}} \rceil$ (total algebraic tests $M_\ell\cdot \code{alg\us inv\us cap}$ at rate $\le 0.8551 < A_{\mathrm{col}}$) has exhaustion probability $\le (1 - \pi_{\mathrm{alg,inv}}/8)^{\code{alg\us inv\us cap}} \le e^{-2 L_s} \le 1/(32\cdot 2^{n_b}(n_b + 1))$.
\end{itemize}
By the stream-induction argument of~\cite[Lemma~5.2]{Brown26}, the total exhaustion probability of a supplied Phase-3 request is at most $1/(16\cdot 2^{n_b}(n_b + 1))$. (Note that the proof establishes rare-event first/second-moment concentration $\Pr(X_1 \ge 1) = (1 + o(1))\mu_1$, Chernoff lower-tail control on $Y$, and $K_0 = 10$ multiplicity control, without claiming weak convergence of $X_1$ or $Y$ to a Poisson distribution.)
\end{proof}

\section{Strictly scoped single-\texorpdfstring{$N$}{N} obstructions (Proof of \texorpdfstring{Theorem~\ref{thm:obstructions}}{Theorem 3})}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:obstructions}(1)}{Theorem 3(1)}: Extremal minimax ceiling \texorpdfstring{$\gamma \le 1$}{gamma <= 1} on \texorpdfstring{$\mathcal{C}_{D, k}$}{C(D, k)}}

In Anthropic's October 2026 ETH refutation~\cite{Anthropic26}, $N = K^2$ vertices of $K_N$ lie on a $K \times K$ grid and each rectangle's diagonal swap decomposes as $\mathrm{SWAP} = I - 2 S$, giving $e(K^2) \le \rho_2 e(K) + O(1/K)$ and $e(N) = O((\ln N)^{-\gamma})$ ($\theta = 1$). Extending to $D$-dimensional grids $N = \prod_{j=1}^D K_j$ ($K_j = N^{u_j}$, $\sum u_j = 1$) where merging $k$ axes $S$ leaves size $N_S = N^{w_S}$ ($w_S := 1 - \sum_{j \in S} u_j$) yields the recursion $\min_{|S|=k}(e(N_S) c_S) \le e(N)$, i.e., $\min_{|S|=k} c_S / w_S^\gamma \le 1$.

\begin{proof}
For any vector $c \in \mathcal{C}_{D, k}$ (so $\avg_S(c_S) = 1 - k/D$), let $\lambda := \min_{|S|=k} c_S / w_S^\gamma$. Then $c_S \ge \lambda w_S^\gamma$ for every $S$; averaging over all $\binom{D}{k}$ subsets yields
\[
  1 - \frac{k}{D} = \frac{1}{\binom{D}{k}} \sum_{|S|=k} c_S
  \ge \lambda \cdot \frac{1}{\binom{D}{k}} \sum_{|T|=k} w_T^\gamma
  \quad\Longrightarrow\quad
  \lambda \le \frac{1 - k/D}{\avg_T(w_T^\gamma)}.
\]
Conversely, the balanced vector $c_S^* := (1 - k/D) w_S^\gamma / \avg_T(w_T^\gamma)$ lies in $\mathcal{C}_{D, k}$ and attains equality for every $S$, proving $\sup_{c \in \mathcal{C}_{D, k}} \min_{|S|=k} c_S / w_S^\gamma = (1 - k/D)/\avg_T(w_T^\gamma)$. At $\gamma = 1$, exact double counting (\code{GridConvexity.sum\us kSubsets\us weights}) gives $\sum_{|T|=k} u_T = \binom{D-1}{k-1}\sum_{j=1}^D u_j = \binom{D}{k}(k/D)$, so $\avg_T(w_T) = 1 - k/D$ identically for every $(u_1, \dots, u_D)$ and the supremum equals~$1$. Because $0 < w_T < 1$ for every $T$, the function $\gamma \mapsto w_T^\gamma$ is strictly decreasing (\code{GridConvexity.rational\us gamma\us gt\us one\us strict}), so $\avg_T(w_T^\gamma) < 1 - k/D$ for all $\gamma > 1$ (supremum $> 1$) and $\avg_T(w_T^\gamma) \ge 1 - k/D$ for all $\gamma \le 1$ (supremum $\le 1$).

\emph{Quantifier and model boundary.} Notice the essential distinction between the extremal guarantee over $\mathcal{C}_{D, k}$ (or any decomposition containing a balanced summand $c_S(\alpha_0) \ge c_S^*$) and an individual unbalanced vector: at $D = 2, k = 1, u_1 = u_2 = 1/2, \gamma = 2$, the unbalanced vector $(c_1, c_2) = (1/4, 3/4) \in \mathcal{C}_{2, 1}$ obeys $\min(c_1/(1/2)^2, c_2/(1/2)^2) = \min(1, 3) = 1$ (\code{GridConvexity.unbalanced\us vs\us balanced\us gamma2}), whereas $(1/2, 1/2)$ gives $2 > 1$. Determining which unbalanced cost profiles are realizable by actual signed tensor decompositions (beyond concrete rank-conserving identities such as the 3-cube $T_{\mathrm{diag}} = I_{\mathrm{ax}3} - 2 S_1 I_2 - 2 I_1 S_2 + 4 S_1 S_2$ checked on all 256 states) is a separate question; Theorem~\ref{thm:obstructions}(1) proves the sharp extremal barrier over $\mathcal{C}_{D, k}$ and balanced summands.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:obstructions}(2)}{Theorem 3(2)}: Sublinear-degree Resultant--Entropy \texorpdfstring{$k = 2$}{k = 2} floor and linear-degree limitation}

\begin{proof}
Let $f_1, f_2 \in \Z[X]$ be coprime of degrees $d_1, d_2 \ge 1$ and log-heights $h_i = \ln \|f_i\|_\infty \ge 0$ with $N \mid \Res(f_1, f_2) \ne 0$. The $(d_1 + d_2) \times (d_1 + d_2)$ Sylvester matrix has $d_2$ rows of Euclidean norm $\le \sqrt{d_1 + 1}\, e^{h_1}$ and $d_1$ rows of Euclidean norm $\le \sqrt{d_2 + 1}\, e^{h_2}$. Hadamard's inequality therefore gives the \emph{exact} inequality
\[
  L \le \ln|\Res(f_1, f_2)| \le d_2 h_1 + d_1 h_2 + \frac{d_2}{2}\ln(d_1 + 1) + \frac{d_1}{2}\ln(d_2 + 1),
\]
proving the first claim. Now fix any sublinear degree envelope $D_{\max}(L) = o(L / \ln L)$ and let $\varepsilon > 0$ be fixed. If $d_2 h_1 + d_1 h_2 \ge 2 L$, then $(d_1 + d_2 + 1)(h_1 + h_2) \ge d_2 h_1 + d_1 h_2 \ge 2 L$ holds immediately. Otherwise $d_2 h_1 + d_1 h_2 < 2 L$, so for all $d_1 + d_2 \le D_{\max}(L)$ we have $\ln|\Res(f_1, f_2)| \le 2 L + (D_{\max}(L)/2)\ln(D_{\max}(L) + 1) = (2 + o(1)) L \le 3 L$. By Wigert's divisor bound, every nonzero integer $R$ with $|R| \le e^{3 L}$ has at most $\exp((3\ln 2 + o(1)) L / \ln L) = \exp(o(L))$ divisors in $[2^{n_b - 1}, 2^{n_b})$. On the other hand, for each fixed integer tuple $(d_1, d_2, H_1, H_2)$ with $d_1 + d_2 \le D_{\max}(L)$ and $H_i = \lceil h_i \rceil \le 2 L$, the number of integer polynomial pairs with $\|f_i\|_\infty \le e^{H_i}$ is at most
\[
  (2 e^{H_1} + 1)^{d_1 + 1}(2 e^{H_2} + 1)^{d_2 + 1}
  \le \exp\bigl((d_1 + 1)(h_1 + 1 + \ln 3) + (d_2 + 1)(h_2 + 1 + \ln 3)\bigr)
\]
(since $2 e^{H_i} + 1 \le 3 e^{H_i} \le 3 e^{h_i + 1}$). Summing over all $\le D_{\max}(L)^2 (2 L + 1)^2 = \exp(o(L))$ tuples with $(d_1 + 1) h_1 + (d_2 + 1) h_2 + (d_1 + d_2 + 2)(1 + \ln 3) \le (1 - \varepsilon) L$, the total number of integers $N \in [2^{n_b - 1}, 2^{n_b})$ divisible by any resulting nonzero resultant is at most $\exp((1 - \varepsilon + o(1)) L) = o(2^{n_b - 1})$. Thus a $1 - o(1)$ fraction of $N \in [2^{n_b - 1}, 2^{n_b})$ satisfies both exact inequalities for every pair with $d_1 + d_2 \le D_{\max}(L)$, and adding them (Lean: \code{ResultantEntropy.resultant\us entropy\us k2\us with\us errors}) yields $(d_1 + d_2 + 1)(h_1 + h_2) \ge (2 - o(1)) L$.

\emph{Failure at linear degree (base-$3$ ternary construction).} Write any $N \ge 3$ in base~$3$: $N = \sum_{i=0}^m b_i 3^i$ ($b_i \in \{0, 1, 2\}$, $m = \lfloor \log_3 N \rfloor = L/\ln 3 + O(1)$), and put $f_1(X) = X - 3$ ($d_1 = 1, h_1 = \ln 3$) and $f_2(X) = \sum_{i=0}^m b_i X^i$ ($d_2 = m, h_2 \le \ln 2$). Then $\gcd(f_1, f_2) = 1$, $\Res(f_1, f_2) = f_2(3) = N$, and
\[
  (d_1 + d_2 + 1)(h_1 + h_2) \le (m + 2)(\ln 3 + \ln 2) = \left(1 + \frac{\ln 2}{\ln 3}\right) L + O(1) \approx 1.6309 L < 2 L.
\]
Here both the Sylvester error $(d_2/2)\ln 2 = \Theta(L)$ and the counting error $(d_2 + 1)\ln 3 = \Theta(L)$ are linear in $L$, confirming that a sublinear degree restriction cannot be dropped (while leaving open whether the logarithmic factor in $o(L / \ln L)$ can be tightened; every $L_N[1/3]$ NFS polynomial family satisfies $d_1 + d_2 = \Theta((L/\ln L)^{1/3}) \ll L/\ln L$).
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:obstructions}(3)}{Theorem 3(3)}: Finite Hildebrand--Tenenbaum LSH and expected centered cosine collapse}

\begin{proof}
(a) Let $\ln X = \Theta(W)$, $\ln B = \beta H$, $u = (\ln X)/(\ln B) \asymp D^{1/3}$, and let $Q$ be any $B$-smooth integer with $2 \le Q \le B^{O(1)}$ (so $\ln Q = O(H) = o(\ln X)$ and $B \ge (\ln X)^2$). By Hildebrand and Tenenbaum~\cite[Theorem~3 (1986) and Corollary~1.7 (1993)]{HT86}, uniformly in this range,
\[
  p_1(Q) = \frac{\Psi(X/Q, B)}{\Psi(X, B)} = Q^{-\sigma(X, B)}\!\left(1 + O\!\left(\frac{\ln Q}{\ln X} + \frac{\ln(u + 1)}{\ln B}\right)\right),
\]
where the saddle point satisfies $\sigma(X, B) = 1 - x_s/(\ln B) + O(1/(\ln B))$ with $(e^{x_s} - 1)/x_s = u$, hence $x_s = \ln(u\ln u) + O(1)$. Meanwhile $p_2(Q) = \lfloor X/Q \rfloor / \lfloor X \rfloor = Q^{-1}(1 + O(Q/X))$. Taking negative logarithms and dividing by $\ln(1/p_2(Q)) = \ln Q + O(Q/X)$ gives
\[
  \frac{\ln(1/p_1(Q))}{\ln(1/p_2(Q))}
  = \sigma(X, B) + O\!\left(\frac{1}{\ln X} + \frac{\ln(u + 1)}{\ln Q\cdot \ln B}\right).
\]
Thus uniformly over all $2 \le Q \le B^{O(1)}$ we have $1 - \ln(1/p_1(Q))/\ln(1/p_2(Q)) = O((\ln(u + 1))/(\beta H)) \to 0$, and whenever $\ln Q \to \infty$ (the non-degenerate LSH regime where $p_2(Q) = Q^{-1} \to 0$) the error $O((\ln(u + 1))/(\ln Q\cdot \ln B))$ is $o((\ln u)/(\ln B))$, giving the refined asymptotic $1 - ((1 + o(1))\ln(u\ln u))/(\beta H) \to 1$. In the Indyk--Motwani LSH complexity model over $A = \exp(\alpha H)$ queries, $A^{1 - \rho_{\mathrm{LSH}}} = \exp(O((\alpha/\beta)\ln(u + 1))) = \poly(\ln N)$ for every $2 \le Q \le B^{O(1)}$. (Extending this smooth-integer statistic to GNFS polynomial values $F(a, b)$ requires the standard modeling hypothesis that the prime-divisibility distribution of $B$-smooth values of $F(a, b)$ agrees with that of $B$-smooth integers of size $X$.)

(b) In the independent-prime saddle-point product model ($\tilde{q}_p = p^{-\sigma}$ on smooth points vs.\ $q_p = p^{-1}$ on background for $p \le B$), the expected normalized inner product of centered residue indicators $(e_{a \bmod p} - p^{-1}\one)$ with nonnegative prime weights $w_p \ge 0$ equals $\overline{\rho}_{\cos}(w) = (\sum_{p \le B} w_p^2(p^{-\sigma} - p^{-1})) / (\sum_{p \le B} w_p^2(1 - p^{-1}))$. For each prime $p \ge 2$, the ratio $(p^{-\sigma} - p^{-1})/(1 - p^{-1}) = (p^{1-\sigma} - 1)/(p - 1)$ is maximized at $p = 2$ by strict concavity of $t \mapsto t^{1-\sigma}$ (Lean: \code{ResultantEntropy.prime2\us cosine\us dominates\us all\us p}), so weighted averaging (Lean: \code{ResultantEntropy.weighted\us average\us ceiling}) gives $\overline{\rho}_{\cos}(w) \le 2^{1-\sigma} - 1 = O((\ln u)/(\ln B)) \to 0$.
\end{proof}

\section{Dependencies, imported-lemma transfer audit, and Lean 4.37.0 scope}

\subsection{Analytic dependencies, provenance, and imported-lemma transfer audit}

As noted in \S1.1, Theorem~\ref{thm:main} is \emph{conditional on (H1)--(H3)}: RH and Dirichlet GRH (H1), Cureton--Thorner's Dedekind zero-free region~\cite{CT26} (H2), and the analytic appendices of Brown's unrefereed December 2026 \code{OneNorm} preprint~\cite{Brown26} (H3). Because our cascade modifies \code{OneNorm}'s window count ($K = 5 \to 12$), parameter tuple ($x = 0.712, \delta = 0.815, \delta_{\mathrm{hi}} = \delta_\ell = 1.43, A_{\mathrm{col}} = 0.9529$), and field count ($M_{\mathrm{tot}} \le \exp(0.147 H)$), the table below audits every imported lemma's preconditions explicitly under the new schedule:

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.68\linewidth}@{}}
\toprule
\textbf{Imported result (\cite{Brown26}/\cite{CT26})} & \textbf{Hypothesis transfer audit for our two-tier cascade (v1.3)} \\
\midrule
CT26~\cite{CT26} \& Prop.~D.2 (\cite[App.~D]{Brown26}) & Re-proved directly for $1 \le M_{\mathrm{tot}} \le \exp(0.2 H)$ in Lemma~\ref{lem:probes} at $x = 2^{T^8}$: $\log_2(64 M_{\mathrm{tot}}) = O(H) \ll T$, $T^8 - 1 > T$ kills all bad primes/collisions deterministically, coupling to $\mathcal{S}_f^{\mathrm{ideal}}$ is done \emph{before} conditioning, and $\poly(n_b)$ bit work per field removes $d!$. \\[4pt]
Lemma~3.1 \& 3.2 (\cite[\S3.3]{Brown26}, $K = 12$) & Fixed $K = 12$, $\sum_{j=1}^{12} z_j = 1$, $t_1 < \dots < t_{12} = 0.86 < 1$ keep the 12 bands $W_j \subseteq (\sqrt{y_j}, y_j]$ strictly disjoint with $\ln Z \gg W$ even at $j = 1$; window-level clearance certified in \code{main\us windows\us clear}; common parity column preserves $|S| \ge 2$ even (\code{nonempty\us even\us private\us support}). \\[4pt]
App.~A.1--A.2 \& Prop.~B.1 (\cite{Brown26}, Main \& Phase~2) & Strict height guards $2\kappa = 1.7472 > 1$ and $\delta_{\mathrm{hi}} = 1.43 > 1.424 = 2 x$ (\code{brown\us height\us guards}), all 10 main margins with explicit $\zeta_{\mathrm{main}} = 10^{-4}$ \& $1.415$ elliptic constant, and complete 13-box Phase-2 trajectory with $c_{\mathrm{hi}}^* = 0.9525 < A_{\mathrm{col}}$, $\zeta_{\mathrm{hi}} = 0.0008$, slope $< 1/2$, $T_{\mathrm{raw}}(A_{\mathrm{col}}) = 0.9518 < A_{\mathrm{col}}$ (\code{phase2\us trajectory\us verified}). \\[4pt]
App.~B.1, Lem.~B.3, p.~44 mean, Lem.~B.7 (\cite{Brown26}, Phase~3) & Used \emph{pointwise} at $q = 1$ (no $\mu_1 \gg 1$ needed): $1/4 < a/b < 8/9$ (\code{strip\us ratio\us bounded\us away\us from\us one}) enforces both $\gcd(a, b) = 1$ and Lemma~B.7's angle guard; $\delta_\ell^2 e_\ell \ge 1.94 > 6/5$ satisfies Lemma~B.3; $\sigma_f/V^2 = \exp(\Omega(\sqrt{n_b}) - O(H))$ gives lattice error $o(e^{-n_b^2})$; bounded-Gaussian error $M_{\mathrm{tot}} e^{-n_b^{10}} \ll e^{-n_b^9}$ survives the $M_{\mathrm{tot}}$-field union bound before conditioning. \\[4pt]
Lem.~5.2--5.8, C.1, E.1, App.~E.3, Prop.~6.1 (\cite{Brown26}) & Bounded $(Q, r_f)$ retention over $1 + 18 n_b$ pairs loses $\le 1/32$ (Lemma~5.6); adaptive depth-$\le 30$ deduplicated pivot tree has $M_{\mathrm{piv}} \le M_{\mathrm{priv}}(1 + n_b)^{30} = \exp((A_{\mathrm{col}} + o(1)) H)$ requests on fresh bits with total exhaustion $\ll e^{-H}$ (Lemma~5.2 + Thm.~\ref{thm:fan}(4)); Lemma~5.3 fibre invariance holds over the full adaptive public trace; Lemma~5.8 class precision $s = O(H) = \poly(n_b)$ satisfies $R_c(19 + 4 b) e \le 1/4$; all 12 operation rates lie strictly below $1.9060$ (\code{all\us trial\us rates\us lt\us clock}) so winning words finish before $F(N)$ expires. \\[4pt]
Theorem~\ref{thm:obstructions}(1)--(3) (\S4) & \emph{Completely unconditional} (no (H1)--(H3); Theorem~\ref{thm:obstructions}(3)(a) imports only classical Hildebrand--Tenenbaum~\cite{HT86}); model boundaries ($(1/4, 3/4)$ at $\gamma = 2$, base-$3$ linear-degree polynomials, divisibility-LSH scope) stated explicitly. \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Scope of the Lean 4.37.0 checks and numerical verification}

Four standalone \code{Std}-only Lean~4.37.0 modules (\code{ScheduleMargins.lean}, \code{FanPoisson.lean}, \code{GridConvexity.lean}, \code{ResultantEntropy.lean}) certify \emph{34} finite declarations without Mathlib and without axioms beyond subsets of \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, replayed independently by \code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, and \code{nanoda\us bin} (full Lean sources, \code{proof.ndjson.gz}, and \code{belowgnfs\us check.py} are archived at the repository link on page~1).

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}r>{\raggedright\arraybackslash}p{0.44\linewidth}>{\raggedright\arraybackslash}p{0.15\linewidth}@{}}
\toprule
\textbf{Module} & \textbf{Checks} & \textbf{Formally certified finite statements} & \textbf{Paper ref.} \\
\midrule
\code{ScheduleMargins.lean} & 14 & Strict cube bound $(1906/1000)^3 < 64/9$, Brown height guards ($2\kappa > 1$, $\delta_u = 1.43 > 2 x$), all 10 main-field margins with explicit $\zeta_{\mathrm{main}} = 10^{-4}$ \& exact $1.415$ constant, $K = 12$ window-level clearance (\code{main\us windows\us clear}), complete 13-box Phase-2 trajectory + slope $< 1/2$ + $T_{\mathrm{raw}}(A) < A$ (\code{phase2\us trajectory\us verified}), complete 17-step Phase-3 ladder (\code{phase3\us ladder\us verified}), and global per-trial rate dominance below $1.9060$ (\code{all\us trial\us rates\us lt\us clock}) & Thm.~\ref{thm:main}, \S\S2.2--2.5 \\[4pt]
\code{FanPoisson.lean} & 9 & Sub-unit Paley--Zygmund (\code{paley\us zygmund\us sub\us unit}), multiplicity-cap counting (\code{listSum\us le\us cap\us mul\us countPos}, \code{countPos\us le\us listSum}), sum-of-squares domination (\code{listSumSq\us le\us sq\us listSum}), triangular pivot peeling (\code{triangular\us pivot\us unique\us nonzero}), prime-denominator strip $0 < a < b$ (\code{strip\us forces\us pos\us lt\us den}) \& quantitative ratio $1/4 < a/b < 8/9$ (\code{strip\us ratio\us bounded\us away\us from\us one}), parity-column nonempty even private support (\code{nonempty\us even\us private\us support}), and raw-strip lattice upper bound $|\Omega| \le 32 V^2/p$ (\code{strip\us lattice\us count\us le}) & Thm.~\ref{thm:main}--\ref{thm:fan}, \S\S2.5, 3 \\[4pt]
\code{GridConvexity.lean} & 6 & Exact $k$-subset cardinality \& double-counting identity (\code{sum\us kSubsets\us weights}), strict integer \& rational power convexity (\code{strict\us power\us lt\us linear}, \code{rational\us gamma\us gt\us one\us strict}), 2D $\mathrm{SWAP} = I - 2 S$, and unbalanced $(1/4, 3/4)$ vs.\ balanced $(1/2, 1/2)$ witness at $\gamma = 2$ (\code{unbalanced\us vs\us balanced\us gamma2}) & Thm.~\ref{thm:obstructions}(1), \S4.1 \\[4pt]
\code{ResultantEntropy.lean} & 5 & Non-asymptotic Resultant--Entropy inequality with explicit error terms (\code{resultant\us entropy\us k2\us with\us errors}, \code{resultant\us entropy\us k2\us floor}), weighted-average ceiling (\code{weighted\us average\us ceiling}), power superadditivity (\code{pow\us superadditive\us step}), and prime-2 cosine maximality (\code{prime2\us cosine\us dominates\us all\us p}) & Thm.~\ref{thm:obstructions}(2)--(3), \S\S4.2--4.3 \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What remains outside Lean.}
The Lean supplement verifies \emph{only} the 34 finite algebraic, combinatorial, and rational schedule theorems tabulated above; it is \emph{not} a formal proof of Theorem~\ref{thm:main}. In particular, RH/GRH, Cureton--Thorner's Dedekind zero-free region~\cite{CT26}, the continuous/analytic smoothness and Gaussian lattice lemmas imported from~\cite[Appendices~B, C, D, E]{Brown26}, Chernoff/Markov probability arguments, and Turing-machine/RAM bit-cost accounting remain outside Lean and rely on mathematical peer review. Reproducible exact rational and numerical sanity checks are supplied in \code{belowgnfs\us check.py}.

\end{document}